\documentclass[11pt,twoside]{article}
\ifdefined\pdftrailerid\pdftrailerid{}\fi
\ifdefined\pdfinfoomitdate\pdfinfoomitdate=1\fi
\ifdefined\pdfsuppressptexinfo\pdfsuppressptexinfo=1\fi
\usepackage[letterpaper,textwidth=6.32in,textheight=8.86in,top=1.08in,headheight=20pt,headsep=15pt,footskip=27pt,centering]{geometry}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm}
\usepackage{graphicx,booktabs,xcolor}
\usepackage[numbers,sort&compress]{natbib}
\definecolor{ink}{HTML}{13384F}
\definecolor{teal}{HTML}{006858}
\definecolor{ruleblue}{HTML}{94B2B5}
\usepackage[colorlinks=true,linkcolor=ink,urlcolor=teal,citecolor=teal,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Optimal Generalization at a Prescribed Training Margin},pdfauthor={Joshua Nunley}}
\makeatletter
\newcommand{\marginhead}[1]{\vbox{\hbox to\textwidth{\sffamily\small\color{ink}#1}\vskip5pt{\color{ruleblue}\hrule height .45pt}}}
\def\ps@running{\let\@oddfoot\@empty\let\@evenfoot\@empty
\def\@oddhead{\marginhead{Optimal Generalization at a Prescribed Training Margin\hfil\color{teal}\bfseries\thepage}}
\def\@evenhead{\marginhead{\color{teal}\bfseries\thepage\hfil\color{ink}\mdseries Joshua Nunley}}}
\renewcommand\section{\@startsection{section}{1}{\z@}{-2.3ex plus -.7ex minus -.2ex}{1.1ex}{\large\bfseries\color{ink}}}
\renewcommand\subsection{\@startsection{subsection}{2}{\z@}{-1.95ex plus -.6ex minus -.2ex}{.75ex}{\normalsize\bfseries\color{ink}}}
\makeatother
\newtheoremstyle{result}{7pt plus 1pt}{6pt plus 1pt}{\itshape}{}{\bfseries\color{ink}}{.}{.45em}{}
\theoremstyle{result}
\newtheorem{theorem}{Theorem}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newcommand{\BlackBox}{\ensuremath{\blacksquare}}
\newcommand{\R}{\mathbb R}
\newcommand{\E}{\mathbb E}
\newcommand{\PP}{\mathbb P}
\newcommand{\N}{\mathcal N}
\newcommand{\KL}{D_{\mathrm{KL}}}

\newcommand{\Law}{\mathcal L}
\newcommand{\1}{\mathbf 1}

\newcommand{\tr}{\operatorname{tr}}
\newcommand{\op}{\mathrm{op}}
\newcommand{\Var}{\operatorname{Var}}

\newcommand{\dd}{\mathrm{d}}

\newcommand{\lead}[1]{\par\smallskip\noindent{\bfseries\color{ink}#1}\enspace}
\newcommand{\fin}{\hfill\BlackBox\par}
\allowdisplaybreaks[1]
\newcommand{\diag}{\operatorname{diag}}

\begin{document}
\thispagestyle{plain}
\begin{center}
{\LARGE\bfseries\color{ink} Optimal Generalization\\[4pt] at a Prescribed Training Margin\par}
\vspace{10pt}
{\large Joshua Nunley\par}
\end{center}
\vspace{3pt}
\begingroup\small\noindent
{\sffamily\bfseries\color{teal}Abstract}\enspace
How accurately can a linear classifier predict a new label if it must fit every training example at a prescribed margin? We determine the sharp limiting error below the positive separability threshold when dimension and sample size grow in a fixed ratio. The lower bound applies to every rule that sees the sample under a spherical prior. An optimal rule projects a posterior direction onto the cone of training constraints. With noisy labels even zero margin has a strictly positive cost. Near maximum margin, a relaxation of $\epsilon$ improves the optimal error by an explicit positive multiple of $\sqrt\epsilon$ to first order. For Gaussian features with logistic, probit or independently flipped threshold labels, including a noiseless threshold, and for two spherical Gaussian classes, one rule attains the frontier without knowing the model. It uses $O(\log n)$ matrix-vector products with high probability at each fixed subcritical margin. The proof replaces the design jointly with its estimated axis by a projected Gaussian experiment. This representation extends to a hidden scalar feature of finite relative entropy with finitely many observed marks, outside at most countably many aspect ratios.
\par\endgroup
\medskip
\noindent{\color{ruleblue}\rule{\linewidth}{.5pt}}\par

\section{Introduction}

The same labeled sample can have many perfect linear classifiers. The hard-margin support vector machine chooses the one that puts its nearest training point as far as possible from the decision boundary. Suppose we are willing to give up some of that distance. How much better could we predict?

Consider two equally likely Gaussian classes in $\R^d$ with identity covariance and means $v$ and $-v$, where $v$ is an unknown unit vector. Let $n,d$ grow with $n/d\to2$. At large dimension the maximum-margin classifier makes errors on about $28.2\%$ of fresh examples. The best sample-based homogeneous linear classifier has error $20.7\%$. It can misclassify training examples. If we insist on fitting every label, how much of the difference is unavoidable?

Our answer is about $1.4$ percentage points. The optimal error rises to $22.1\%$ under the perfect-fit constraint. The remaining six points are a cost of the choice of separator. In this example an optimal procedure starts with the signed sample mean, projects it onto the closed convex cone of weak separators, and normalizes. An arbitrarily small positive margin can remove ties. The test error calculation accounts for using the same observations to construct the mean and to define the cone.

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{margin.pdf}
\caption{Best achievable test error versus required margin, at two examples per dimension. The left panel uses class means $\pm v$ with $\|v\|=1$. The right panel uses a Gaussian halfspace with independent label flips. The lines are asymptotic predictions. The markers show mean achieved margin and mean test error over 32 samples of size 1,024, with vertical bars of two standard errors. Constrained markers use a fixed-height quadratic program. Circles use the known model and diamonds estimate the direction without model information. Finite-sample errors can lie below an asymptotic curve. Section~\ref{sec:numeric} gives the protocol.}\label{fig:trade}
\end{figure}

Figure~\ref{fig:trade} gives the entire curve and a second example. The comparison is over \emph{all} rules which see the training data and return a homogeneous linear classifier. This includes rules that search over exponentially many directions. The rules need not minimize a surrogate loss or run in polynomial time. Their only informational restriction is that the true population direction is hidden. We take the uniform prior on this direction for the converse. A prescribed margin is fixed before the dimension limit. Throughout, high probability means probability tending to one in that limit. Rotation-equivariant rules have the same performance for each fixed direction, and our attaining procedures can be chosen that way. In particular a guarantee required uniformly over all population directions cannot improve on the curve.

\subsection{Three consequences}

\lead{A price for fitting and a price for increasing the margin.}
With noisy labels the best linear classifier that fits every training example has strictly higher test error than the best unconstrained predictor in this class. For a noiseless Gaussian halfspace there is no such loss at zero margin. In either case each strictly higher required margin below the maximum strictly increases the optimal error (Theorem~\ref{th:class}). At a positive maximum margin the curve has a vertical tangent. Giving up $\epsilon$ of the margin reduces the best possible test error by order $\sqrt\epsilon$ with a specified coefficient (Theorem~\ref{th:endpoint}). In the two-class Gaussian example the relative risk of insisting on maximum margin can grow without bound as the classes become easier to separate. A vanishing relative reduction in the margin suffices to attain the unconstrained risk up to a factor tending to one (Corollary~\ref{cor:strong}).
\lead{Knowing the teacher changes the answer.}
There are two obvious constraints on test accuracy. The learner cannot estimate the unknown direction better than the best unconstrained predictor. It also cannot do better than the best separator one could select by looking directly at the true direction. Each constraint matters. Even their intersection gives a strictly optimistic answer at every submaximal margin in the noisy case (Corollary~\ref{cor:oracle}). The missing term in the calculation accounts for the dependence between the estimated direction and the constraints.

\lead{A learning rule without a specified loss or noise level.}
A single procedure attains the frontier for logistic and probit labels with Gaussian features, noiseless and independently flipped Gaussian halfspaces, and two Gaussian classes of equal spherical covariance as above. The procedure sees the data and the required margin. It estimates a one-dimensional distribution from its own iterates, uses a small validation set to choose a direction, and incorporates \emph{all} observations into the final constraints. It uses $O(\log n)$ matrix-vector products with high probability for every fixed margin below the limit (Theorem~\ref{th:fast}). The general statistical answer needs only a uniqueness hypothesis on a scalar optimization, valid outside at most countably many aspect ratios. The fast procedure needs a further condition. We give an example showing how the distinction can arise.

\subsection{Why the same sample can be used twice}

In a binary problem with equally likely opposite labels we work with the signed observations $X_i=Y_i U_i$, so a unit vector $w$ meets margin $\kappa$ if $Xw\ge\kappa\mathbf1$. In the models here, test error decreases as $w$ aligns with the unknown $v$. Write $e$ for the unit direction of the posterior mean of $v$. For each $w$ selected from the sample, the alignment $w^\top v$ is within $o_p(1)$ of $\sqrt p\,w^\top e$, with $p$ given by one scalar optimization. This tells us which point in the cone to select. It does not tell us what accuracy that point achieves, since $e$ is itself a complicated function of every constraint.

Theorem~\ref{th:replace} reduces the calculation to a Gaussian matrix with a rank-one constraint. Consider the more general problem in which the data have a single special direction and independent standard Gaussian noise off it. The coordinate along the special direction has an arbitrary distribution of finite relative entropy, potentially dependent on a discrete mark observed with each row. Even without a fast way to estimate the direction, we can replace the entire sample and an actual posterior axis by a simpler experiment. In coordinates starting at the new axis the matrix has the form
\[
                        [\,z\ \mid\ (I-ff^\top/\|f\|^2)W\,],
\]
with an independent Gaussian matrix $W$ and iid pairs $(z_i,f_i)$ from a scalar conditional expectation. The form applies when $p>0$. If $p=0$, the matrix reduces to pure Gaussian noise on the scale of the theorem.

There is a geometric reason for the missing left direction $f$. The observed axis approximately satisfies a stationarity equation. In the replacement this equation is exact, forcing all remaining columns to be orthogonal to the same scalar score vector. Ignoring this restriction can change the answer. The replacement error is small in Frobenius norm compared to the norm of one column. That metric still allows a few badly misclassified points. To obtain an exact training guarantee we prove a positive slack in a dual system of linear inequalities and transfer that slack.

The proof of replacement has three parts. A comparison of predictive laws for one more sample identifies the axis even if it has a sign symmetry. Leaving out two rows then identifies the relevant stationary equation. Finally a volume estimate around an approximately stationary direction gives exactly the likelihood cost of the observed matrix. This equality is what lets us use Gaussian concentration in the remaining block after choosing the direction.
\subsection{Related work and organization}

\lead{Choosing a separator.}
The distinction between a center of the feasible classifiers and a maximum-margin classifier has a long history. For a noiseless halfspace and the uniform prior, the posterior direction comes from the center of mass of the version space, as in Bayes point machines \citep{bpm}. The separability phase transition for logistic data was determined by \citet{candessur}, and \citet{montmargin} characterize the generalization error of maximum margin under a Gaussian design. Optimal performance over classes of convex losses and comparisons to Bayes prediction appear in \citet{taheri,aubin}. \citet{mzz} study geometric overlap bounds and a linear objective for selecting a classifier, including in the negative-margin problem.

Especially close is \citet{chen}, who give large deviation principles for a uniformly chosen interpolator and for posterior samples in logistic and Gaussian mixture data under sample-ratio restrictions. They also study maximizing an empirical-mean objective in their equation (3.29). In the Gaussian location example the signed sample mean is sufficient for the axis. Hence their objective points in exactly the posterior direction. Their constraint uses the unit ball and a fixed height. At nonnegative margins every feasible nonzero vector with positive objective can be normalized without decreasing its margin or objective. Our question concerns the best error a selector can achieve given only the sample. We account for its full dependence on the sample, give a converse against any such selector, and work through the positive-margin separable regime including more examples than dimensions. We restrict margins to be nonnegative. The contribution here is the sharp comparison among all sample-based selectors, including the effect of estimating the objective from the constraints themselves.

\lead{Single-index inference.}
The scalar information formula for Gaussian features has substantial precedent in the theory of generalized linear models \citep{glm}. With Gaussian prior the input term after optimization has the form $(q+\log(1-q))/2$. For unsupervised learning from an anisotropic feature, \citet{reimann} and \citet{buhot} give early statistical mechanics treatments. Equation (17) of \citet{buhot} gives the stationary equation of our scalar objective with squared overlap $q$. See also \citet{conde} for recent replica calculations, and \citet{lesieurcluster,lelmix} for Gaussian mixtures. We prove the formula here for the exact spherical prior, allowing general dependence between the observed mark and the special coordinate and assuming only finite conditional relative entropy. The main use of the formula is to determine what happens to the rest of the design after inference.

\lead{Using observations again after fitting.}
Gaussian conditioning on the entire history in approximate message passing (AMP) is classical \citep{bayatimp}. \citet{celentano} gives Gaussian comparison after AMP. \citet{mze} study two-stage AMP and attainable training and test performance for multi-index models. Their single-index calculation gives the same stationary equation. In their equation (73), take $c^2=p/(1-p)$ and $\alpha=1/u^2$. The iteration from zero can select a smaller root than the global maximizer in~\eqref{eq:optp}. We use AMP for an efficient estimate when this iteration reaches the global optimum. Adaptive estimation of channel parameters and empirical Bayes denoising have been developed in other AMP problems \citep{kamilov,pca,score}. Here we estimate the score directly from scalar messages on the same observed data. On the inference side \citet{saenz} use deletion of observations to describe finite-dimensional posterior marginals in generalized linear models.

Our proof of the full matrix representation is closer to conditioning on a single Thouless--Anderson--Palmer (TAP) solution. \citet{huang} transfers bounds from a planted perturbed TAP critical point for the Ising perceptron. See also \citet{hmp} on conditioning at a random critical point. The two-sided Gaussian projection and determinant estimates have precedents in Kac--Rice analyses of empirical risk \citep{maillard,asgari}. We use an ellipsoid of directions around an approximately stationary fit. No exact nearby critical point or finite-sample curvature sign is required. The cost identity yields a coupling with the observed Bayesian axis, even if the elementary iterative procedure for estimating that axis stalls.

Section~\ref{sec:model} states the representation. Sections~\ref{sec:class}--\ref{sec:endpoint} derive the classification results, with the normal integral in Section~\ref{sec:normal}. Sections~\ref{sec:unknown}--\ref{sec:numeric} give the adaptive rules and numerical checks. Sections~\ref{sec:entropy}--\ref{sec:transfer} prove the representation independently of the classification application. Section~\ref{sec:checks} describes the proof checks and reproducibility materials.
\section{A Gaussian experiment after estimating a direction}\label{sec:model}

There are $n$ independent rows conditional on a direction $v$ uniform on the unit sphere in $\R^d$, with $n,d\to\infty$ and $d/n\to u^2$, $u>0$. Each row has an observed mark $M$ in a fixed finite set with full-support law $\pi$. Given the mark draw a scalar $G$ with law $h_M\,\gamma$, where $\gamma$ is standard Gaussian. The row is
\begin{equation}\label{eq:row}
                  X_i=G_i v + P_v^\perp Z_i,\qquad
           P_w^\perp=I-ww^\top/\|w\|^2 .
\end{equation}
Here $Z_i$ is an independent standard Gaussian vector and $X$ has rows $X_i^\top$. We observe $M^n,X$, never $v$. The unmarked model uses a constant mark. We assume only
\[
              \E\log h_M(G)<\infty .
\]
The entropy inequality with the test $g^2/4$ gives $\E G^2\le4\E\log h_M(G)+2\log 2$, using truncation first. For example, in a single-index model with Gaussian features, let $M$ be the response and take $h_m(g)=\PP(M=m\mid G=g)/\pi_m$, discarding null marks. Another example has just one mark and $G$ distributed as a mixture of Gaussians. In this case the covariates themselves contain the signal.

Let $N\sim\gamma$ be independent. Use the scalar observation
\[
             B_q=\sqrt q\,G+\sqrt{1-q}\,N,\qquad
       \Psi(q)=\KL(\Law(M,B_q)\,\|\,\pi\otimes\gamma).
\]
The only condition on the aspect ratio for our main reduction is uniqueness of
\begin{equation}\label{eq:optp}
 p=\arg\max_{0\le q<1}
           \left\{\Psi(q)+\frac{u^2}{2}\big(q+\log(1-q)\big)\right\}.
\end{equation}
The maximum exists. Gaussian smoothing makes $\Psi$ continuous as proved in Section~\ref{sec:common}, and the penalty tends to $-\infty$ at one. To see why ties occur at most countably often, compare maximizers at two different values of $u^2$. Adding their optimality inequalities and using strict decrease of $q+\log(1-q)$ shows that every maximizer at the larger ratio lies weakly to the left of every maximizer at the smaller one. The open intervals between distinct extreme maximizers are therefore disjoint and each contains a rational. For $0<q<1$ let $h_{j,q}$ be the density ratio of $B_q$ given mark $j$ relative to $\gamma$ and write $f_q(j,b)=\partial_b\log h_{j,q}(b)$. We omit the mark from these functions when there is only one. Use $B=B_p$. If $p>0$ define
\begin{equation}\label{eq:marks}
        \zeta=\E[G\mid M,B]/\sqrt p,\qquad
              F=\frac{p}{1-p}(\zeta-B),\qquad a=\E F^2 .
\end{equation}
In particular $F=f_p(M,B)$ as shown in Section~\ref{sec:common}, and these quantities are ordinary scalar posterior calculations. We will see that $a=u^2p^2/(1-p)>0$. The conditional mean in~\eqref{eq:marks} is strictly increasing in $B$ for each mark, so $B,F$ are measurable from $M,\zeta$.

Write $m=\E[v\mid M^n,X]$, $A=\E[vv^\top\mid M^n,X]$. For $p>0$ form an observable unit direction $e$. Unless \emph{every} conditional law $h_j\gamma$ is symmetric, take $e=m/\|m\|$. In the symmetric case take a uniform vector on the unit sphere of the top eigenspace of $A$. Use a uniform random direction on exceptional zero denominators. In the symmetric case orient the truth for evaluation by replacing $v,G_i$ simultaneously by their negatives if $v^\top e<0$.

\begin{theorem}[Gaussian replacement and prediction]\label{th:replace}
Under the assumptions above, for $p>0$ draw independently a uniform unit vector $e_0$, an iid list $(M_i^0,z_i,f_i)$ of law $(M,\zeta,F)$ and a matrix $W$ of independent standard normals. Set
\begin{equation}\label{eq:surrogate}
              X_0=z e_0^\top+P_f^\perp W P_{e_0}^\perp
\end{equation}
with $P_0^\perp=I$. The actual and generated observations admit couplings such that in probability
\begin{equation}\label{eq:replacement}
          \frac{\|X-X_0\|_F}{\sqrt n}
           +\|e-e_0\|+\frac1n\sum_i\1_{\{M_i\ne M_i^0\}}\ \to\ 0 .
\end{equation}
Moreover $\|A-p ee^\top\|_F\to0$ and every data-dependent unit vector $w$, possibly using independent randomness, satisfies
\begin{equation}\label{eq:predict}
                         w^\top v=\sqrt p\,w^\top e+o_p(1) .
\end{equation}
For $p=0$ the same claims hold with $X_0=W$ and the fitted axis omitted throughout, so both the overlap in~\eqref{eq:predict} and $\|A\|_F$ vanish.
\end{theorem}

Thus one can optimize simultaneously over arbitrary directions in the coupled experiment, including directions selected by exhaustive search. Every unit vector has score error $o_p(1)$ in empirical root mean square, with a common bound. The prediction claim holds for each procedure which has no access to the truth. It would be false for a uniform supremum over directions chosen with knowledge of $v$. There is no assertion that the conditional law of the matrix at an exactly specified empirical fit is Gaussian. Nor is there an assertion that arbitrary discontinuous estimators return close outputs under the coupling.
\section{The best test error compatible with fitting every label}\label{sec:class}

A learning rule has to predict from a sample that it may also be required to classify perfectly. How well could it do if we allowed \emph{any} way of choosing a linear classifier? We answer this at each specified nonnegative training margin. The optimum generally differs both from the unrestricted predictor and from the predictor with the largest possible margin.

Observe pairs $(U_i,Y_i)$ with $Y_i$ independent fair signs and $U_i=Y_i X_i$, where $X_i$ follows~\eqref{eq:row} without marks. Thus $X_i$ are the observed signed rows and the extra signs give no information. Suppose $h$ is nonconstant nondecreasing, $\E G^2\ge1$ and $\operatorname{ess\,inf}G\le0$, with the finite entropy and uniqueness conditions of Section~\ref{sec:model}. The following examples will be used throughout.
\begin{itemize}
\item For standard Gaussian features and $\PP(Y=1\mid U)=\ell(U^\top v)$, with $\ell$ nonconstant and nondecreasing and $\ell(-g)=1-\ell(g)$, take $h=2\ell$ and $\E G^2=1$. The logistic and probit links are $\ell(g)=(1+e^{-\theta g})^{-1}$ and $\ell(g)=\Phi(\theta g)$ with $\theta>0$. A threshold flipped independently with probability $\eta\in[0,1/2)$ has $\ell(g)=\eta+(1-2\eta)\1_{\{g>0\}}$ off zero, with the noiseless case at $\eta=0$.
\item For two spherical Gaussian classes with means $\pm\mu v$ and identity covariance, take $G\sim\N(\mu,1)$ with $\mu>0$.
\end{itemize}
Unit $w$ predicts $\operatorname{sign}(U^\top w)$ with normalized training margin $\min_i X_i^\top w$. Its conditional probability of error on a fresh pair is
\begin{equation}\label{eq:error}
         \mathcal R(c)=\E\Phi\left(-\frac{cG}{\sqrt{1-c^2}}\right),
                     \qquad c=v^\top w ,
\end{equation}
extended continuously at the endpoints. For $|c|<1$, the signed score on a fresh row is $cG+\sqrt{1-c^2}\,N$ with $N$ standard Gaussian independent of $G$, from the coordinate perpendicular to $v$. The error decreases strictly in $c$ by comparing $h(g)$ with $h(-g)$ on the positive half-line. The same comparison gives $\mu=\E G>0$ in general. Hence $p>0$ since $\Psi(q)\ge q\mu^2/2$ by the entropy bound for a mean. Without a fit constraint the best error tends to $\mathcal R(\sqrt p)$ by Theorem~\ref{th:replace}. At zero required margin the weak inequalities permit training ties. The construction at the end of Section~\ref{sec:cone} achieves strict classification.

Take the scalar variables $\zeta,F$ of~\eqref{eq:marks}. The score $F$ is strictly positive since Gaussian smoothing has strictly positive derivative for a nonconstant nondecreasing density ratio. Also
\begin{equation}\label{eq:ratio}
                  \E[\zeta F]=p(\E G^2-1+u^2)>0 .
\end{equation}
Indeed $\E[B F]=\E[B^2]-1$ by the conditional mean formula. Let $N'$ be a fresh independent standard normal. For $\kappa\ge0$ and $t\in\R$ put
\[
        b_\kappa(t)=\kappa\sqrt{1+t^2}-t\zeta .
\]
Use the scalar cost
\begin{equation}\label{eq:dist}
       D_\kappa(t)=\inf\{\E D^2:
                  D\ge b_\kappa(t)-N',\quad \E[FD]=0\}.
\end{equation}
These are functions of the scalar experiment and $N'$. An empty infimum is $+\infty$. The cost is convex in $t$ by mixing feasible displacements and using convexity of the hurdle. It is infinite when $\E[Fb_\kappa(t)]>0$, in particular at negative $t$. At equality use $D=b_\kappa(t)-N'$. When $\E[Fb_\kappa(t)]<0$ use
\begin{equation}\label{eq:root}
      D=\max\{b_\kappa(t)-N',\lambda F\},\qquad
                        \E[FD]=0.
\end{equation}
Indeed the last condition has a unique solution by strict increase from a negative limit to infinity, and the pointwise projection onto the allowed half-line minimizes $\E[D^2-2\lambda FD]$. More precisely, writing $H=b_\kappa(t)-N'$ and $D_*=\max(H,\lambda F)$, every feasible $D$ satisfies
\[
  \E D^2-\E D_*^2
   = \E(D-D_*)^2+2\E[(D_*-\lambda F)(D-D_*)]
   \ge \E(D-D_*)^2 .
\]
On the event where the first factor in the product is positive, $D_*=H\le D$. At the weighted-mean boundary, $F(D-H)$ is nonnegative with zero mean, so $D=H$ almost surely. In the interior the calculation needs just a scalar root and expectations.

Define
\[
    \kappa_*=\sup\{\kappa\ge0:\inf_t D_\kappa(t)<u^2\},
       \qquad t_\kappa=\sup\{t:D_\kappa(t)\le u^2\},
\]
using $\kappa_*=0$ if the first set is empty. Use $l(t)=t/\sqrt{1+t^2}$ and $l(\infty)=1$.

\begin{theorem}[Optimal test error at fixed training margin]\label{th:class}
For each $0\le\kappa<\kappa_*$ the sharp error is
\begin{equation}\label{eq:sharp}
                          \mathcal R(\sqrt p\,l(t_\kappa)).
\end{equation}
For every data-based rule the probability of meeting the margin and improving on~\eqref{eq:sharp} by any fixed positive amount tends to zero. There are rules meeting the margin and approaching this error in probability. The bound uses the uniform prior and applies also at each fixed direction to equivariant procedures. The attaining rules work at each fixed direction.

For $\kappa>\kappa_*$ with high probability no linear classifier meets the margin. If $\inf_t D_0(t)>u^2$ there is no weak separator with high probability either. For $\kappa_* >0$ the largest normalized margin converges to $\kappa_*$. No finite-sample feasibility claim at a critical equality is intended.
\end{theorem}

When $\PP(G<0)>0$ every feasible constraint in the theorem, even just correct classification of all training labels, costs a strictly positive amount of prediction accuracy. For a noiseless Gaussian threshold there is no cost at zero margin, but every strictly positive margin in the stated range incurs a loss. Within the range of positive margins the cost increases strictly. We will prove these assertions below and give a fast algorithm for the familiar links listed above and the Gaussian location model.
\subsection{Scalar geometry of the margin test}\label{sec:scalargeom}

Here are details about the endpoints. The function $D_\kappa(t)$ is jointly lower semicontinuous in $(\kappa,t)$ since bounded minimizing sequences have weak limits in $L^2$ along subsequences and the constraints pass to those limits. It is continuous where $\E[Fb_\kappa(t)]<0$ by continuity of the root in~\eqref{eq:root} and dominated convergence. At each finite $t$ where it is finite, decreasing $\kappa$ by a positive amount within $[0,\infty)$ makes the cost strictly smaller. Indeed otherwise the unique minimizer for the lower hurdle would still meet the higher one. But the lower hurdle is active with positive probability by~\eqref{eq:root} and Gaussian tails. Also $D_\kappa(t)$ diverges as $t\to+\infty$ whenever $\PP(\zeta<\kappa)>0$, by the squared positive part of the lower bound in~\eqref{eq:dist}. The essential infimum of $\zeta$ equals that of $G$ divided by $\sqrt p$ by the monotone Gaussian tilt, including an unbounded lower tail. To see this, condition on $B=b$ and write the law as an exponential tilt by $\sqrt p\,b/(1-p)$ of a fixed law proportional to $\exp(-pG^2/(2(1-p)))$ times the original. As this parameter tends to minus infinity, comparison with any interval of positive mass farther to the left sends both probability and first absolute moment on each upper tail strictly above the essential infimum to zero.

It follows that $\kappa_*$ is finite by~\eqref{eq:ratio} and the necessary condition $\E[F b_\kappa(t)]\le0$. For $\kappa>\kappa_*$ there is no $t$ with $D_\kappa(t)\le u^2$ by strict decrease on lowering the margin. For $\kappa<\kappa_*$ there is a positive $t$ with strict inequalities
\begin{equation}\label{eq:strict}
                 \E[F b_\kappa(t)]<0,\qquad D_\kappa(t)<u^2
\end{equation}
by decreasing a larger admissible margin. The supremum defining $t_\kappa$ is approachable with both inequalities strict by convexity. Each such point persists for a slightly increased margin.
For $\kappa_2>\kappa_1\ge0$ both below $\kappa_*$, $t_{\kappa_2}$ is finite and attained. At this point~\eqref{eq:strict} holds for $\kappa_1$, so $t_{\kappa_1}>t_{\kappa_2}$ by continuity. The finiteness assertion also holds at zero if $\PP(G<0)>0$. If $G\ge0$ almost surely then $\zeta>0$ almost surely, and $D_0(t)\to0$ as $t\to+\infty$. For large $t$ the root in~\eqref{eq:root} lies between any fixed negative number and zero, by dominated convergence at the negative number and strict positivity of $\E[F(-t\zeta-N')_+]$. This gives the limit by a second application of dominated convergence. Thus $t_0=\infty$ in this case. These facts give all the claimed comparisons once~\eqref{eq:sharp} is proved.

We record a dual test. Let $P_F^\perp$ here denote projection off $F$ in scalar $L^2$. Then
\begin{equation}\label{eq:dual}
 D_\kappa(t)\le u^2\quad\Longleftrightarrow\quad
 \E[Y(b_\kappa(t)-N')]\le u\|P_F^\perp Y\|_2
                                      \quad\text{for every }Y\ge0\text{ in }L^2 .
\end{equation}
Indeed the ball of radius $u$ in $F^\perp$ minus the positive cone is closed and convex by weak compactness of the ball. Test membership by separation. Its support is finite only on nonnegative tests, giving exactly the right side. A strict violation has a bounded nonnegative continuous witness as a function of $(\zeta,F,N')$ by $L^2$ approximation, taking conditional expectations first if necessary.

\subsection{A Gaussian comparison for the feasible directions}\label{sec:cone}

For clarity we prove the random matrix step. Condition on the scalar lists $z,f$ in the surrogate and work in coordinates starting at $e_0$. Write $A_0=P_f^\perp W'$ for the residual block with $W'$ of size $n$ by $d-1$ independent standard Gaussian. A unit vector of inner product $l(t)$ with $e_0$ has margin $\kappa$ or greater when its remaining unit direction $x$ satisfies
\[
                 A_0 x\ge b,\qquad b=\kappa\sqrt{1+t^2}\,\mathbf 1-tz .
\]
We need estimates robust to matrix errors $o_p(\sqrt n)$ in operator norm.
\lead{A forbidden $t$.}
Suppose $D_\kappa(t)>u^2$. With high probability
\begin{equation}\label{eq:forbid}
      \min_{\|x\|=1}\max_{y\ge0,\,\|y\|\le1} y^\top(b-A_0 x)
                                                  \ge c\sqrt n
\end{equation}
for some fixed $c>0$. Indeed by Gordon's Gaussian min--max inequality \citep{gordon}, the conditional mean on the left is bounded below up to $O(1)$ by the conditional mean of
\[
        \max_{y\ge0,\,\|y\|\le1}
                    \{y^\top(b-P_f^\perp g)-\|h'\|\,\|P_f^\perp y\|\}
\]
with independent standard Gaussians $g\in\R^n,h'\in\R^{d-1}$. For this and the next comparison add one independent standard normal times $\|P_f^\perp y\|$ to the matrix process, at cost $O(1)$ in mean. Its covariance minus that of the vector process at two indices equals
\[
    (1-x^\top x')\big(\|P_f^\perp y\|\|P_f^\perp y'\|
                                  -(P_f^\perp y)^\top P_f^\perp y'\big)\ge0 .
\]
It vanishes for equal minimizing index in both applications. The deterministic offset is identical. This proves the comparisons by the Gaussian inequality, or by Gaussian interpolation of a soft minimum of soft maxima on finite nets, since mixed second derivatives across different minimizing indices are nonnegative. Here one minimizes $h'^\top x$ by pointing against $h'$.

Apply a witness from~\eqref{eq:dual} rowwise at $(z_i,f_i,g_i)$, dividing by its Euclidean norm. The displayed maximum divided by $\sqrt n$ is bounded away from zero with high probability by the law of large numbers, using $\|h'\|/\sqrt n\to u$ and $\|g-P_f^\perp g\|=O_p(1)$. The lower bound transfers to the conditional means with high probability since the maximum is nonnegative, and Gaussian concentration in $W'$ proves~\eqref{eq:forbid}. This proof also excludes a neighborhood of $t$ since $b/\sqrt n$ has a uniformly bounded Lipschitz constant in $t$ with high probability.

\lead{A strictly feasible $t$.}
When~\eqref{eq:strict} holds, with high probability for some fixed $c>0$,
\begin{equation}\label{eq:robust}
          \min_{y\ge0,\,\|y\|=1}
                 \big\{\|A_0^\top y\|-y^\top b\big\}\ge c\sqrt n .
\end{equation}
Indeed maximize over a unit $x$ in the norm and compare now to the minimum over the indicated $y$ of
\[
                 \|h'\|\,\|P_f^\perp y\|-y^\top(b-P_f^\perp g).
\]
Take the vector $d'$ of iid copies of~\eqref{eq:root} using $g_i$ as $N'$. Then $d'\ge b-g$, $\|d'\|/\sqrt n\to\sqrt{D_\kappa(t)}<u$ and $\|(I_n-P_f^\perp)d'\|=o_p(\sqrt n)$ by the orthogonality constraint. Hence the expression divided by $\sqrt n$ is bounded below uniformly by
\[
             (u-\sqrt{D_\kappa(t)})\|P_f^\perp y\|-o_p(1).
\]
For small $\|P_f^\perp y\|$ use instead the value at $y=f/\|f\|$, which converges after division by $\sqrt n$ to $-\E[F b_\kappa(t)]/\sqrt a>0$. Indeed with $f_0=f/\|f\|$ we have $a_y=y^\top f_0\ge0$ and
\[
    \|y-f_0\|^2=2(1-a_y)\le 2(1-a_y^2)=2\|P_f^\perp y\|^2.
\]
The normalized expression has bounded Lipschitz constant with high probability. This gives a positive bound for the normalized minimum. It transfers to the conditional means by uniform integrability, using the norm bound $(\|h'\|+\|b\|+\|g\|)/\sqrt n$. The matrix minimum is again $1$-Lipschitz as a function of $W'$, proving~\eqref{eq:robust}.

The latter inequality implies there exists $x$ in the \emph{ball} $\|x\|\le1$ with $A_0x\ge b$, by separation of $b$ from the image of the ball minus the positive orthant if it were infeasible. It holds also under any perturbation of matrix and right side with sum of operator and Euclidean norms at most $c\sqrt n/2$, with the constant halved.
\lead{Transferring to the real sample.}
By~\eqref{eq:replacement} both strict conclusions transfer to the true matrix in coordinates starting at the fitted $e$. Indeed rotate $e_0$ to $e$ by a rotation at operator distance $o_p(1)$ from identity. The matrices have operator norm $O_p(\sqrt n)$, so the residual operator error and the right side error for fixed $t$ are $o_p(\sqrt n)$.

For the upper bound, on any closed set of candidate inner products strictly inside $(-1,1)$ with $D_\kappa(t)>u^2$, a finite cover by the excluded neighborhoods proves infeasibility with high probability. The endpoint $-1$ is excluded with a neighborhood by $\E[\zeta F]>0$ and $F>0$, so $\PP(\zeta>0)>0$. Indeed the negative part of $-Xe-\kappa\mathbf1$ has norm bounded below by a positive multiple of $\sqrt n$ and nearby vectors change this by at most their distance times $\|X\|_{\op}$. Similarly $+1$ is excluded when $\PP(\zeta<\kappa)>0$. In all other cases $t_\kappa=\infty$ within our stated regimes. This rules out all strictly better alignments with $e$ and gives the impossibility statements. Apply~\eqref{eq:predict} to each rule to obtain the bound on test error.

Conversely choose $t>0$ satisfying~\eqref{eq:strict}. In the coordinates starting at $e$, use the ball feasibility conclusion to find a vector $x\perp e$, $\|x\|\le1$ such that
\begin{equation}\label{eq:realball}
            X(te+x)\ge\kappa\sqrt{1+t^2}\,\mathbf 1.
\end{equation}
This is a convex problem using only observed data, for instance choose the minimum norm feasible vector and a default on failure. The unit normalization of $te+x$ meets the margin and has inner product at least $l(t)$ with $e$. By~\eqref{eq:predict}, taking $t$ arbitrarily close to $t_\kappa$ and a diagonal sequence proves attainability. When $\kappa=0$ one can avoid ties altogether by using a slightly larger positive margin for each fixed strict $t$, as shown in Section~\ref{sec:scalargeom}. Rotational equivariance gives the claim at fixed $v$. Taking margins arbitrarily close to $\kappa_*$ gives convergence of the largest margin when $\kappa_*>0$. This completes Theorem~\ref{th:class}.\fin
\section{How much prediction does maximum margin sacrifice?}\label{sec:endpoint}

The maximum margin itself is an established object in high-dimensional statistics. The frontier measures the difference in prediction between maximizing it and asking for a specified fraction of it. In particular a small reduction in the required margin has an effect of strictly larger order on the best attainable test error.

\begin{theorem}[Maximum margin and its neighborhood]\label{th:endpoint}
Suppose $\kappa_*>0$ under the assumptions of Theorem~\ref{th:class}. There is a unique $t_*>0$ with $D_{\kappa_*}(t_*)=u^2$. It has $\E[F b_{\kappa_*}(t_*)]<0$. Write $R(t)=\mathcal R(\sqrt p\,l(t))$. Then every classifier of asymptotically maximum margin has test error converging to $R(t_*)$, even if chosen with access to $v$. As $\epsilon\downarrow0$ after the dimension limit, the best data-based error at training margin $\kappa_*-\epsilon$ is
\begin{equation}\label{eq:squareroot}
   R(t_*)-
    |R'(t_*)|\sqrt{\frac{2\partial_\kappa D_{\kappa_*}(t_*)}
                              {\partial_{tt} D_{\kappa_*}(t_*)}}\sqrt\epsilon
                 +o(\sqrt\epsilon),
\end{equation}
with strictly positive coefficient.

For every $0\le\kappa<\kappa_*$, project $e$ orthogonally onto the cone
\[
               C_\kappa=\{w:Xw\ge\kappa\|w\|\mathbf1\}
\]
and normalize the result, using a default for zero. The resulting vector attains~\eqref{eq:sharp} and any data-based unit vector satisfying the margin and attaining this error up to $o_p(1)$ is $o_p(1)$ away in norm.
\end{theorem}
\textit{Proof.}
For any positive margin and finite $t$ with strict weighted-mean inequality, write $b=b_\kappa(t)$ and let $\lambda$ solve~\eqref{eq:root}. By completing the square,
\begin{equation}\label{eq:lagrange}
        D_\kappa(t)=\max_{\lambda'\in\R}
             \{\E(b-N'-\lambda' F)_+^2-(\lambda')^2 a\}.
\end{equation}
Indeed for each $\lambda'$ the expression is a lower bound by minimizing $\E[D^2-2\lambda' FD]$ over the pointwise constraints, and equality holds at the specified root. The expression is twice continuously differentiable there by the second moments and independent Gaussian noise. Its second derivative in $\lambda'$ is strictly negative since $\PP(b-N'<\lambda' F\mid \zeta,F)>0$ and $F>0$. Thus the optimized function is twice continuously differentiable on this open set. Put $L=(b-N'-\lambda F)_+$. We have
\begin{align*}
       \partial_\kappa D_\kappa(t)&=2\sqrt{1+t^2}\,\E L>0,\\
       \partial_{tt}D_\kappa(t)&\ge
         2\E[\1_{\{L>0\}}(\partial_t b)^2]+
                     2\kappa(1+t^2)^{-3/2}\E L>0.
\end{align*}
For the second bound hold the maximizing $\lambda$ fixed, which gives a touching lower function. The same argument gives strict curvature also at zero margin and $t>0$ since $\zeta$ is nonconstant.

We check that a finite minimizer at positive margin cannot have $\E[F b_\kappa(t)]=0$. At such a point
$\partial_t\E[F b_\kappa(t)]=-\E[F\zeta]/(1+t^2)<0$.
Write $b_h=b_\kappa(t+h)$ for small $h>0$. On the event $A_K=\{b-N'<-K F\}$ let
\[
            D_h=b_h-N'+\delta_h\1_{A_K},\qquad
               \delta_h=-\E[F b_h]/\E[F\1_{A_K}].
\]
The denominator is positive for every finite $K$. This is feasible, and at $h=0$ gives the boundary cost. The derivative at zero of $\E D_h^2$ is at most
\[
        2\E[(b-N')\partial_t b]+2K\,\partial_t\E[Fb],
\]
negative for large fixed $K$. Thus moving inward lowers the cost.

Take $\kappa\uparrow\kappa_*$ with strict feasible points. They stay bounded by coercivity already at $\kappa_*/2$, so some limiting point has cost at most $u^2$ by lower semicontinuity. There cannot be a point of strictly smaller cost. If it is on the boundary first move it inward by the preceding argument, then increase the margin by continuity. This contradicts the definition of $\kappa_*$. Thus all feasible points at the endpoint are interior minimizers and there is just one by strict convexity there. The upper feasibility argument~\eqref{eq:forbid} excludes every closed set of inner products away from $l(t_*)$, even at margins tending to $\kappa_*$ since nearby margins change the normalized right sides continuously on compact $t$ intervals, and the exclusions near $\pm1$ persist. Apply~\eqref{eq:predict} to the ordinary maximum-margin solution. If two unit vectors have margins tending to the positive $\kappa_*$ then their average also has margin at least $\kappa_*-o_p(1)$ before normalization. Its norm must tend to one, or normalization would contradict maximality. This gives norm closeness and the test error claim uniformly over near maximizers.

As $\kappa\uparrow\kappa_*$, $t_\kappa\to t_*$ by compactness and uniqueness. It solves $D_\kappa(t_\kappa)=u^2$ near the endpoint and lies strictly above $t_*$, since lowering the margin makes $t_*$ strictly feasible. Write $h=t_{\kappa_*-\epsilon}-t_*$, $A=\partial_\kappa D_{\kappa_*}(t_*)$ and $B=\partial_{tt}D_{\kappa_*}(t_*)$. At the minimum $\partial_tD=0$, so Taylor's formula gives
\[
 r_\epsilon=\frac{Bh^2/2-A\epsilon}{\epsilon+h^2}\longrightarrow 0,
 \qquad \frac{h^2}{\epsilon}=\frac{A+r_\epsilon}{B/2-r_\epsilon}.
\]
Both mixed and pure margin terms of second order are $o(\epsilon+h^2)$. The positive root and a first-order expansion of $R$ give~\eqref{eq:squareroot}. The derivative $R'(t_*)$ is strictly negative by differentiating~\eqref{eq:error} and pairing $g$ with $-g$, since $0<p<1$ and $t_*$ is finite.

Finally write $e_C$ for the cone projection. For feasible unit $w$, the projection inequality gives
\[
      e^\top w\le e_C^\top w=\|e_C\|
              \left(1-\tfrac12\|w-e_C/\|e_C\|\|^2\right)
\]
when $e_C\ne0$, with equality for the normalized projection. Indeed the residual is in the polar cone and orthogonal to $e_C$. With high probability the maximum is positive by strict feasibility at some positive $t$. It converges to $l(t_\kappa)>0$ by the margin proof. The last assertion follows by~\eqref{eq:predict} and strict monotonicity of the error.\fin
\subsection{Why intersecting two known bounds gives the wrong answer}\label{sec:oracle}

One might guess a simpler rule for the best test accuracy. First bound the alignment of a learned direction by the best possible estimate of $v$. Second bound it by the best geometric alignment of any classifier meeting the margin, even one selected by an oracle who knows $v$. The worse of the two bounds may look like the cost of having both constraints. It is strictly optimistic.

Write $c_{\rm or}(\kappa)$ for the largest limiting alignment with $v$ possible with access to $v$ and the sample at margin $\kappa$. With the assumptions above the usual Gaussian margin calculation gives, for $0\le\kappa<\kappa_*$,
\begin{align}
     J_\kappa(c)&=\E(\kappa-cG-\sqrt{1-c^2}\,N')_+^2-u^2(1-c^2),\\
     c_{\rm or}(\kappa)&=\max\{0\le c\le1:J_\kappa(c)\le0\}.
                                                    \label{eq:oracle}
\end{align}
Here is one verification. Repeat the Gaussian comparisons of Section~\ref{sec:cone} around the true axis, with column $G^n$ and no left projection. At $c=l(t)$ the scalar cost is $\E(\kappa\sqrt{1+t^2}-tG-N')_+^2$. The same dual test and two comparisons hold, simply dropping the orthogonality condition and taking the positive part for the optimal displacement. A strict point exists at each $\kappa<\kappa_*$ by applying the upper comparison at a slightly larger feasible margin and then lowering it. Indeed a data-based feasible rule there can attain positive limiting alignment strictly below one. Convexity of the cost in $t$ gives attainment up to every smaller tolerance at the right endpoint as before. The endpoint $c=1$ is excluded when $\PP(G<\kappa)>0$ and otherwise at zero margin with noiseless labels the truth itself works.

\begin{corollary}\label{cor:oracle}
For $0\le\kappa<\kappa_*$ and $\PP(G<\kappa)>0$ the best data-based alignment satisfies
\[
       \sqrt p\,l(t_\kappa)<\min\{\sqrt p,\ c_{\rm or}(\kappa)\}.
\]
At maximum positive limiting margin the oracle and learned alignments coincide.
\end{corollary}
\textit{Proof.}
Use $l=l(t)\in(0,1)$, $c=\sqrt p\,l$ and $\beta=(1-p)/p$. The effect of learning the axis is visible in the scalar objective. Divide~\eqref{eq:lagrange} by $1+t^2$, use $\zeta=B+\beta F$ and shift the multiplier to obtain
\begin{equation}\label{eq:penalty}
 \frac{D_\kappa(t)-u^2}{1+t^2}=\max_{\tau\in\R}
 \left\{\E(\kappa-lB-\sqrt{1-l^2}\,N'-\tau F)_+^2
             -a(\tau-l\beta)^2-u^2(1-l^2)\right\}
\end{equation}
on the strict weighted-mean domain. At $\tau=0$ the expression is exactly $J_\kappa(c)$ since $\beta^2a=u^2(1-p)$. Its derivative in $\tau$ at zero is
\[
        -2\E[F(\kappa-lB-\sqrt{1-l^2}\,N')_+]+2a l\beta
                           =\frac{\dd}{\dd l}J_\kappa(\sqrt p\,l).
\]
Indeed differentiate the representation at $\tau=0$ in $l$, integrate by parts in the two scalar variables and use $a\beta=u^2p$. The relative score of $B$ is $F$. These integrations are valid by truncation, using the second moments of $B,F$.

Take $t=t_\kappa$. It is finite and positive and the weighted-mean condition is strict since $t_\kappa$ exceeds a strictly feasible point. Hence $D_\kappa(t_\kappa)=u^2$. Its derivative in $t$ is strictly positive by convexity and the strictly feasible point to its left. If $J_\kappa(c)=0$, zero would maximize in~\eqref{eq:penalty}. By the derivative identity its derivative in $l$ at fixed $\tau=0$ would also be zero. But the two sides as functions of $l$ at this fixed multiplier touch with the left side everywhere at least as large, contradicting its strictly positive derivative. Thus $J_\kappa(c)<0$, so even a larger alignment is feasible in~\eqref{eq:oracle}. The last assertion follows from Theorem~\ref{th:endpoint}.\fin
\subsection{One normal integral for two Gaussian classes}\label{sec:normal}

For two normal classes with means $\pm\mu v$, $m_0=\sqrt{\mu^2+u^2}$, $p=\mu^2/m_0^2$, and the fitted direction $e$ is simply the normalized signed sample mean. Thus the cone projection gives an especially simple optimal rule. Here $\zeta$ is standard normal shifted by $m_0$ and $F=\sqrt p\,\mu$ is constant. Let
\[
    K(x)=\E(x-N)_+=x\Phi(x)+\varphi(x),\qquad
    V(x)=\Var((x-N)_+)=(1+x^2)\Phi(x)+x\varphi(x)-K(x)^2.
\]
For $V(x)<u^2$ put
\begin{equation}\label{eq:gaussianparam}
   l_x=\sqrt{1-V(x)/u^2},\quad
   \kappa_x=m_0 l_x-K(-x),\quad
                 R_x=\Phi(-\mu^2 l_x/m_0).
\end{equation}
If separation with positive limiting margin is possible, the optimal curve runs from the first zero of $\kappa_x$ to its unique maximum, at $K(x)=u^2 l_x/m_0$.

Indeed divide the scalar hurdle by $\sqrt{1+t^2}$. With $l=l(t)$ this gives $\kappa-m_0l$ plus a standard Gaussian, while the mean-zero displacement has squared budget $u^2(1-l^2)$. By~\eqref{eq:root} the minimum-cost displacement for a strictly negative mean hurdle is distributed as $(x-N)_+-K(x)$, where $x-K(x)=\kappa-m_0l=-K(-x)$. At the right endpoint of feasible $l$ for a given margin below the maximum the budget binds, by continuity and strict weighted-mean feasibility there. The latter follows since this endpoint is strictly above some $l$ satisfying~\eqref{eq:strict}. Thus~\eqref{eq:gaussianparam} holds. As $V'(x)=2K(x)\Phi(-x)>0$,
\[
            \kappa_x'=\Phi(-x)\big(1-m_0 K(x)/(u^2 l_x)\big).
\]
It changes sign exactly once, and the increasing branch of the margin gives the larger $l_x$ and smaller error. The endpoint follows by continuity.
\subsection{A vanishing relative relaxation can change the error by an unbounded factor}\label{sec:strong}

In the two Gaussian classes suppose that after the proportional limit we let the signal $\mu$ grow at fixed $u>0$. Let $R_{\rm free}$ be the limit of the optimal error without a training requirement, $R_{\max}$ the limiting error at maximum margin, and $R_\kappa$ that of the best rule at a smaller required margin.

\begin{corollary}\label{cor:strong}
In this order of limits,
\[
 \kappa_*=m_0-(1+o(1))\sqrt{2\log m_0},\qquad
        \log(R_{\max}/R_{\rm free})\sim\frac{\mu}{\sqrt{2\log\mu}} .
\]
For every fixed $b\ge\sqrt2$ the margin $\kappa=m_0-b\sqrt{\log m_0}$ is feasible for large $\mu$ and
\begin{equation}\label{eq:strong}
      \log(R_\kappa/R_{\rm free})\sim
           \frac{m_0^{\,2-b^2/2}}{\sqrt{2\pi}\,u^2 b^3(\log m_0)^{3/2}} .
\end{equation}
Thus the relative error tends to one for $b\ge2$ and diverges for $\sqrt2\le b<2$. More precisely for fixed $s$ take $y_0^2=4\log m_0-3\log\log m_0+s$ with $y_0>0$. Then
\[
     \frac{R_{m_0-y_0}}{R_{\rm free}}
                \longrightarrow\exp\left(\frac{e^{-s/2}}{8\sqrt{2\pi}u^2}\right).
\]
The margin ratio $\kappa/\kappa_*$ tends to one in all these cases. The zero-margin optimal fit also has $R_0/R_{\rm free}\to1$. All the errors tend to zero, so this distinction concerns relative risks.
\end{corollary}
\textit{Proof.}
Use~\eqref{eq:gaussianparam}. For $y\to\infty$,
\[
                 K(-y)\sim\frac{\varphi(y)}{y^2},\qquad
                 V(-y)\sim\frac{2\varphi(y)}{y^3}.
\]
Indeed in the first two positive-part moments substitute $N=-y-z/y$ and integrate over $z>0$ by dominated convergence. The square of the mean is negligible in the second. At the peak write $x=-y_*$. The identity $K(-y_*)=u^2 l_{-y_*}/m_0$ forces $y_*\to\infty$, so $l_{-y_*}\to1$ and $y_*\sim\sqrt{2\log m_0}$. Therefore
\[
            1-l_{-y_*}^2\sim 2/(m_0 y_*),\qquad
     \kappa_{-y_*}=m_0l_{-y_*}-y_*-K(-y_*) .
\]
In particular the peak is positive for large signals. To see directly that the positive values of this branch yield feasibility, at such a point the mean hurdle is strictly negative and the scalar cost equals its budget. Lowering the margin gives both strict inequalities. This also verifies the maximum assertion without assuming a priori separation.
Write $A=\mu^2/m_0$. For any $l\to1$ from below,
\[
     \log\frac{\Phi(-A l)}{\Phi(-A)}
               \sim \tfrac12 A^2(1-l^2)
\]
by integrating $\varphi(x)/\Phi(-x)\sim x$ between $Al$ and $A$. This argument gives relative precision even for a vanishing logarithm. At $l=l_{-y_*}$ this proves the maximum-margin risk claim.

The logarithm of the peak equation more precisely gives
\[
      y_*^2=2\log m_0-2\log(2\log m_0)-2\log(\sqrt{2\pi}u^2)+o(1).
\]
Put $y_0=b\sqrt{\log m_0}$ with $b\ge\sqrt2$, or take $y_0$ in the finer scaling of the statement. The point on the increasing branch with margin $m_0-y_0$ has $x=-y$ with
\[
             y_0=y+K(-y)+m_0(1-l_{-y}).
\]
For large $m_0$, $y_0-1/y_0>y_*$ and at $y=y_0$ the right side exceeds $y_0$. At $y=y_0-1/y_0$ the last two terms are $o(1/y_0)$ by the tail formulas, since $m_0\varphi(y_0)$ is bounded. Monotonicity gives a solution between these two points, and the same estimates throughout that interval give $y_0-y=o(1/y_0)$. Hence $\varphi(y)\sim\varphi(y_0)$. Substituting $1-l_{-y}^2=V(-y)/u^2$ in the integrated tail ratio gives $\log(R_\kappa/R_{\rm free})\sim m_0^2\varphi(y_0)/(u^2y_0^3)$, proving both limits. The zero-margin statement follows by monotonicity.\fin
\section{What if the distribution is unknown?}\label{sec:unknown}

The construction in Theorem~\ref{th:endpoint} uses the true law to compute the posterior direction. The value in Theorem~\ref{th:class} can be attained without this knowledge. We first give an information-theoretic argument. The next section gives an efficient rule for the familiar examples.

\begin{theorem}[Adaptation without a computational restriction]\label{th:universal}
One sequence of rules, given only the sample and $\kappa$, attains the margin and the limiting error in Theorem~\ref{th:class} for every fixed model in that theorem with $\kappa<\kappa_*$. This does not require knowing the family of density ratios.
\end{theorem}

\textit{Proof.}
Work on the signed rows. Reserve the last $\lfloor\sqrt n\rfloor$ for validation. We first produce a list of unit vectors from the preceding rows. Let $P_d^m$ be the true marginal law of $m$ rows with the spherical prior and let $Q_d^m$ be a consistent mixture over a countable list of scalar densities $h_k$ with fixed positive mixing weights $w_k$. Use normalized exponentials of bounded rational step functions with rational cut points. For every $h$ of finite relative entropy, $\inf_k\KL(h\gamma\|h_k\gamma)=0$. Indeed truncate $\log h$ above and below and renormalize, then approximate each bounded truncation by uniformly bounded step functions in $L^1(\gamma+h\gamma)$. The original log density is integrable under $h\gamma$ and the exponentials of the truncations are bounded by $1+h$.

By including the latent direction and conditioning on it,
\[
       \KL(P_d^n\|Q_d^n)\le \inf_k\{-\log w_k+n\KL(h\gamma\|h_k\gamma)\}
                                =o(n)
\]
where the last bound is after infimizing over $k$. Thus the sum over $m=0,\ldots,n-1$ of expected divergences from the next-row predictive law under $P$ to the one under $Q$ is $o(n)$ by the chain rule.
For each $j=2,\ldots,\lceil\log n\rceil$, independently choose $x$ uniformly on $[1-1/j,1-1/(2j)]$ and use the first $m=\lfloor xn\rfloor$ rows. These avoid the validation sample for large $n$. Produce a unit vector maximizing the probability of positive score under the $Q$ predictive law up to $1/n$. This is measurable using a countable dense family as the predictive law has a density. For each fixed $j$ the expected total variation distance between the two predictive laws tends to zero by Pinsker's inequality and the chain rule bound, since the probability of any $m$ is at most $2j/n$. Hence the candidate's expected test error is at most that of the posterior direction computed using the true law on these $m$ rows, plus $o(1)$.

For almost every fixed $x$ this reference error tends in expectation to $\mathcal R(\sqrt{p_x})$, where $p_x$ uses aspect ratio $u^2/x$. This follows from Section~\ref{sec:model} since only countably many ratios may lack uniqueness. As $x\uparrow1$, $p_x\to p$ by uniqueness at the specified ratio. Take the validation winner in the list. Its expected error has upper limit at most $\mathcal R(\sqrt p)$ by uniform validation concentration on the list, bounded convergence for each fixed $j$, then $j\to\infty$. The selected vector cannot improve on that error by a fixed amount with nonvanishing probability, by~\eqref{eq:predict} for the whole sample. It thus has error converging in probability to $\mathcal R(\sqrt p)$, and by the same identity converges in norm to $e$. Independent uniform rotation before selection and inversion afterwards gives equivariance in law.

Use this estimate instead of $e$ in the full-sample cone projection, including the validation rows. The support of the cone intersected with the unit ball is $1$-Lipschitz in the objective, and the optimum is positive with high probability. This proves the claim. For strict classification at $\kappa=0$ one can use margin $1/n$, since every fixed strictly feasible $t$ works at a slightly larger fixed margin.\fin
\section{A fast learning rule for the optimal margin tradeoff}\label{sec:algorithm}

The convex program~\eqref{eq:realball} uses a posterior direction that could in principle be expensive to find. In a broad class of models we can estimate the direction by approximate message passing, then reduce the training violations by first-order updates. The procedure does not need to know the link function or the distribution of the scalar feature. We specify a sufficient scalar condition. Let
\[
         I(s)=2\Psi'(s)=\frac{\E f_s(B_s)^2}{s},\quad
             I(0)=(\E G)^2,\qquad
         T(s)=\frac{I(s)}{I(s)+u^2}\quad(0\le s<1).
\]
Here and below there is a single mark. $I$ is continuous and nondecreasing by Section~\ref{sec:entropy}, including continuity at zero by the expression
\[
          S_s(B_s)=\frac{f_s(B_s)}{\sqrt s}
                    =\frac{\E[G\mid B_s]-\sqrt s B_s}{1-s}
\]
and conditional Jensen as $s\downarrow0$. Indeed for $b$ in a compact set the likelihood kernel for $B_s=b$ converges to the standard Gaussian density uniformly there at each fixed input and is bounded for $s$ small. Dominated convergence gives $\E[G\mid B_s=b]\to\mu$ locally uniformly. Tightness handles the random argument, and the squares of the conditional means are uniformly integrable by comparison with conditional expectations of $G^2$. In particular $I(s)=\E S_s(B_s)^2$. Use $S_0=\mu$. Assume
\begin{equation}\label{eq:easy}
           T(s)>s \qquad (0\le s<p).
\end{equation}
Since $T(p)=p$, iteration of $T$ starting at zero converges to $p$.

\begin{theorem}[Computation]\label{th:fast}
There is a single rule, given only the data and the desired margin, with the following guarantee. For every model of Theorem~\ref{th:class} satisfying~\eqref{eq:easy} and every fixed $0\le\kappa<\kappa_*$, it meets the margin on every training point with high probability and attains the error in~\eqref{eq:sharp} up to $o_p(1)$. With high probability this takes $O(\log n)$ matrix-vector products and $O(nd\log n)$ elementary operations. For unconstrained prediction its first stage alone attains limiting error $\mathcal R(\sqrt p)$. The same rule applies without knowing which of the following examples generated the data. The Gaussian location model, logistic and probit links, hard threshold and hard threshold with independent flip probability below one half have unique $p$ and satisfy~\eqref{eq:easy} for all positive $u$.
\end{theorem}

\lead{The three stages.}
First learn a scalar score from matrix products on a training subset. Next choose one of the resulting unit vectors on reserved rows. Finally restore those rows and enforce the constraints on the entire matrix, first on average and then coordinate by coordinate. The first two steps estimate a direction. They need no information about the target margin. Only the last step uses $\kappa$.

\subsection{Checking the scalar condition}

For a normal location shift $I(s)=\mu^2$ and $p=\mu^2/(\mu^2+u^2)$. For a log-concave density ratio and $\E G^2=1$ we have
\[
              -s/(1-s)\le\partial_b f_s\le0,\qquad
             \E \partial_b f_s(B_s)=-\E f_s(B_s)^2 .
\]
The lower bound follows from conditional variance. The upper bound follows by preservation of log concavity by Gaussian convolution. The mean identity follows by parts and $\E[B_s f_s(B_s)]=0$. For the logistic link this gives
\[
                  I'(s)=\E(\partial_b f_s(B_s))^2/s^2
                                           \le I(s)/(1-s).
\]
Here~\eqref{eq:entropyder} applies by direct differentiation. For the logistic density ratio each fixed positive derivative is bounded in absolute value by a constant times the density ratio, and the same holds for the smoothed derivatives on compact subintervals. This justifies the integrations and differentiations. Thus $(1-s)I(s)/s$ decreases strictly from infinity and crosses $u^2$ at most once. It must cross since otherwise the objective in~\eqref{eq:optp} is nondecreasing and yet tends to minus infinity.
For a probit, threshold or independently flipped threshold let
\[
      G \ \text{have density ratio}\quad
        h(g)=1+\alpha\big(2\Phi(\sqrt{\rho/(1-\rho)}\,g)-1\big),
                      \quad 0<\alpha,\rho\le1 ,
\]
using the threshold limit at $\rho=1$. Smoothing replaces $\rho$ by $\rho s$. Put $c_s=\sqrt{\rho s/(1-\rho s)}$ and write $\varphi$ for the standard normal density. By averaging the score square over opposite signs,
\[
 I(s)=\frac{4\alpha^2\rho}{1-\rho s}
      \E_{N\sim\gamma}\frac{\varphi(c_s N)^2}
                      {1-\alpha^2(2\Phi(c_s N)-1)^2}.
\]
The integrand as a function of $|c_s N|$ decreases strictly. Indeed at $\alpha=1$ its logarithmic derivative for $x>0$ is $-2x+r(x)-r(-x)$ with $r(x)=\varphi(x)/\Phi(-x)$. This is strictly negative since $1-r'(x)$ is the variance of a standard normal conditioned to exceed $x$. Smaller $\alpha$ only decreases the logarithmic derivative. Again $(1-s)I(s)/s$ decreases strictly, giving uniqueness and~\eqref{eq:easy}.
\subsection{Estimating the posterior direction by products}

We give the finite-iteration calculation for this design to avoid requiring a state evolution theorem with non-Gaussian covariates. It uses Gaussian conditioning as in \citet{bayatimp}. Start with $w_0=0$, $r_0=0$, $b_0=\mathbf1$, $L_0=0$, $d_0=\mu$, $D_0=\sqrt{\mu^2+u^2}$. For $i\ge1$ take nonconstant continuously differentiable functions $\phi_i$ of at most linear growth with derivative of at most quadratic growth. Given $r_i$, the scalar recursion uses
\begin{align*}
   B_i'&=r_i G+\sqrt{1-r_i^2}\,N,\qquad
                   L_i=\E\phi_i'(B_i'),\\
   d_i&=\E[G\phi_i(B_i')]-r_i L_i,\qquad
             D_i=\sqrt{d_i^2+u^2\E\phi_i(B_i')^2}.
\end{align*}
Set $r_{i+1}=d_i/D_i$ for $i\ge0$, using choices giving positive $d_i$. The algorithm uses
\begin{equation}\label{eq:iter}
 \begin{aligned}
    w_{i+1}&=(X^\top b_i/n-L_i w_i)/D_i,\\
    y_{i+1}&=X w_{i+1}-(u^2/D_i)b_i,\qquad
             b_{i+1}=\phi_{i+1}(y_{i+1}) .
 \end{aligned}
\end{equation}
For each fixed $i\ge1$,
\begin{equation}\label{eq:se}
       \|w_i\|\to1,\qquad v^\top w_i\to r_i,\qquad
      \Law_n(G_j,y_{i,j})\to\Law(G,B_i')
\end{equation}
in probability, with quadratic transport for the empirical laws.

Before the proof, note that by Gaussian integration by parts
\[
             d_i=\E[\phi_i(B_i')S_{r_i^2}(B_i')].
\]
For instance $\E \phi_i'(B_i')=\E[(B_i'-f_{r_i^2}(B_i'))\phi_i(B_i')]$. Thus take $\phi_i=f_{r_i^2}$, for which $r_{i+1}^2=T(r_i^2)$. These functions have the indicated growth by the Gaussian score bounds below. The only exception to nonconstancy is a Gaussian location shift, since a constant relative score implies a unit-variance normal law for $B_s$ and hence also for $G$ by characteristic functions. For this exception the first vector already has the optimal limiting alignment and the subsequent deterministic updates repeat that vector up to the scaling in the left message. Indeed $\phi_i$ is a positive constant, so $L_i=0$, and both terms defining $y_{i+1}$ agree with those at the first step. Thus the first-step assertion suffices. At every fixed step in the other cases we will use~\eqref{eq:se} with the indicated scalar choice.

\lead{Proof of~\eqref{eq:se}.}
In coordinates off $v$ the matrix divided by $\sqrt n$ is an independent Gaussian matrix $A'$ of variance $1/n$ per entry. Condition on the truth and scalar column for analysis. Let $a_i$ denote the part of $w_i$ off $v$ in these coordinates, $H_i=b_i/\sqrt n$ and set $a_0=0$. By construction
\[
   (A')^\top H_i=D_i a_{i+1}+L_i a_i,\qquad
    A'a_{i+1}=(y_{i+1}-(v^\top w_{i+1})G^n)/\sqrt n
                                         +(u^2/D_i)H_i .
\]
Here $G^n$ is the true scalar column. The right side on the axis in~\eqref{eq:iter} gives $v^\top w_{i+1}\to r_{i+1}$ by the left empirical law through $i$ and the law of large numbers at $i=0$.

The joint version of the induction uses $B_i'=r_iG+N_i$ where the $N_i$ are centered jointly Gaussian independent of $G$. With $P_{ij}=\E[\phi_i(B_i')\phi_j(B_j')]$ and the initial function interpreted as the constant $1$, the limiting Gram of the $a_i$ has entries
\[
          C_{i+1,j+1}=\E N_{i+1}N_{j+1}
                        =u^2P_{ij}/(D_i D_j),\qquad i,j\ge0.
\]
In particular $C_{ii}=1-r_i^2$ for $i\ge1$. All finite Gram matrices inverted below are positive definite in the limit. A positive definite covariance for the left Gaussian noises gives linear independence of the constant and subsequent nonconstant functions of separate inputs by full conditional support. This gives positive definiteness at the next step by the formula for $C$. The initial constant is nonzero.

At each request the unseen block of $A'$ off the previous forward and transpose spans is a projected fresh Gaussian matrix, by conditioning successively on the adaptive replies. At transpose step $i$ take $Q=(a_1,\ldots,a_i)$ and $H=(H_0,\ldots,H_{i-1})$. Regress $H_i$ on $H$ with coefficients $b'_j$ and residual $H^\perp$. The conditional reply is
\[
  (A')^\top H_i=\sum_{j<i}b'_j (A')^\top H_j
      + Q(Q^\top Q)^{-1}(A'Q)^\top H^\perp
                 + P_Q^\perp g'\|H^\perp\|/\sqrt n
\]
with $g'$ fresh standard Gaussian. The projections here are off column spans, with empty blocks omitted. All earlier corrections in $A'Q$ are orthogonal to the residual. Gaussian integration by parts gives $\E N_k\phi_j(B_j')=C_{kj}L_j$ for $j\ge1$ and zero for the initial constant. Thus the middle term equals $L_i a_i-\sum_{j<i}b'_j L_j a_j+o_p(1)$ in norm. Subtraction in the update gives the stated Gram for the new $D_i a_{i+1}$ by regression and a fresh orthogonal innovation of squared norm $u^2\|H^\perp\|^2+o_p(1)$.

For the forward step now include $H_i$ in $H$ and retain $Q$. Regress $a_{i+1}$ on $Q$ with coefficients $c_k$ and residual $a^\perp$. Then
\[
    A'a_{i+1}=\sum_{k=1}^i c_k A'a_k+
      H(H^\top H)^{-1}((A')^\top H)^\top a^\perp
                      +P_H^\perp g\|a^\perp\|/\sqrt n
\]
with fresh standard Gaussian $g$. By the new Gram convergence, the vector before Gram inversion has entry at $j\le i$ equal up to $o_p(1)$ to
\[
             u^2\left(P_{ji}/D_i-\sum_{k=1}^i c_kP_{j,k-1}/D_{k-1}\right).
\]
Indeed $a^\perp$ kills all the previous $L_j a_j$ terms. The middle term therefore cancels the corrections in the displayed forward identities. Removing the finite-rank projection on the fresh Gaussian costs $o_p(1)$ in norm. This gives exactly Gaussian regression of $N_{i+1}$ on its predecessors, including the independent innovation of variance the limiting squared norm of $a^\perp$. Equivalently couple the finitely many steps to independent fresh Gaussian columns with this triangular recursion. The errors in empirical root mean square tend to zero by the Gram convergences and continuity with linear growth. Indeed convergence in empirical root mean square to a list with convergent second moments gives uniformly small squared tails in probability, so one can truncate first and use uniform continuity on compacts. This proves the joint empirical law by iid quadratic transport convergence, completing the induction.

\subsection{Learning the scalar score from the iterates}\label{sec:adaptive}

We now remove all model parameters from the algorithm. We count evaluation of a scalar exponential and a square root as elementary operations and make no claim about bit complexity. Reserve $\lfloor\sqrt n\rfloor$ observations for validation. In the following iteration temporarily use $n,X$ for the remaining sample size and signed matrix. Its aspect ratio has the same limit. All logarithms are natural. For small samples where there are no candidates use a default unit direction. Make the following changes to~\eqref{eq:iter}.
\begin{enumerate}
\item Take $u^2=d/n$ in the algorithm. Start with $w_0=0$, $b_0=\mathbf 1$, $L_0=0$. Use the actual norm $D_i=\|X^\top b_i/n-L_i w_i\|$ for the denominator in both updates.
\item To produce $b_{i+1}$ from $y_{i+1}$, fit a Gaussian mixture density $\hat\rho$ to the empirical law of the entries of $y_{i+1}$. Use common variance
\begin{equation}\label{eq:variance}
               \hat\sigma^2=\frac{d\|b_i\|^2}{n^2 D_i^2}
\end{equation}
clipped to $[1/n,1]$. The fit is specified below. Use
\[
   \hat\phi(x)=x+(\log\hat\rho)'(x),\quad
   b_{i+1}=\hat\phi(y_{i+1}),\qquad
   L_{i+1}=n^{-1}\sum_j\hat\phi'(y_{i+1,j}).
\]
\item Keep the right vectors from $w_1$ through step $\lceil\log n\rceil$. On a zero denominator terminate the iteration, keeping the previous candidates. Use a default unit vector for an empty list.
\end{enumerate}
We prove agreement with the preceding calculation at each \emph{fixed} step. We never need uniform state evolution with growing step count.

\lead{A concrete fit.}
Use the distance $\Delta$ between laws given by the $L^2$ norm of the difference of their densities after convolution with a standard normal. Approximate the closest mixture of normals of variance $\hat\sigma^2$ in this distance, using the grid of means $j/m$ for $|j|\le m^2$ with $m=\lceil n^{1/4}\rceil$. A vanishing additive error suffices. To specify one algorithm, start at the zero-mean component. At step $j=0,\ldots,m^3-1$ move a fraction $2/(j+2)$ towards the component minimizing the linearization of the squared distance. The gap in the squared objective is $O(1/m^3)$ uniformly. Indeed if the current gap is $g$, taking fraction $\eta$ leaves gap at most $(1-\eta)g+C\eta^2$ by comparison to the optimum and a uniform bound on the $L^2$ norms of the convolved densities. Denoting the gap after $j$ moves by $g_j$, the first move gives $g_1\le C$. Induction gives $g_j\le 4C/(j+2)$ for $j\ge1$. Inner products of convolved Gaussian components or point masses are evaluations of a Gaussian density at the difference of means, with the two convolved variances added. Computing the data and grid inner products, the updates, and evaluating the mixture scores costs $O(nm^2+m^7)$ operations, within $O(nd)$ per iteration.

Suppose the input empirical law converges weakly to $\Law(B_s)$ for a fixed $0<s<1$ and $\hat\sigma^2\to1-s$. Then the fitted mixing law converges weakly to $\Law(\sqrt s G)$. Indeed the input laws converge also in $\Delta$ by the bounded continuous Gaussian kernel formula. Grid approximation of $\Law(\sqrt s G)$ by rounding and clipping gives a candidate with vanishing distance. To verify the converse take any vaguely converging subsequence of fitted mixing probabilities, possibly losing mass at infinity. The convolved densities of the corresponding mixtures converge pointwise to the convolution of the vague limit with a normal of variance $2-s$, since the kernels vanish uniformly at infinity. By the vanishing $L^2$ discrepancy this equals the density of $B_s$ convolved with a standard normal almost everywhere. Uniqueness of characteristic functions now identifies the vague limit, including its full mass. This proves weak convergence. The same deterministic argument applies to convergence in probability by subsequences.

\lead{Gaussian score bounds.}
The fitted density and its first two derivatives therefore converge uniformly on compact sets to those of $B_s$ by Gaussian smoothing. The limiting density is strictly positive, so $\hat\phi,\hat\phi'$ converge on compacts to $f_s,f_s'$. They have respective linear and quadratic growth bounds with fixed constants on events of probability tending to one. To see this consider a mixture with mixing variable $A$ having probability at least $c>0$ in $[-K,K]$ and with noise standard deviation $\sigma$ bounded above and below by positive constants. Given output $x$, the posterior first and second moments of $|x-A|$ are bounded by $C(1+|x|)$ and $C(1+x^2)$. Inside $|x-A|\le 2(|x|+K+1)$ this is immediate. For the remaining part divide the Gaussian tail integrand by $c\exp(-(|x|+K)^2/(2\sigma^2))$, a lower bound on the unnormalized denominator, and use exponential decay. The two log density derivatives are the posterior mean of $(A-x)/\sigma^2$ and the posterior variance of $A$ divided by $\sigma^4$ minus $1/\sigma^2$. This proves the bounds for the fitted mixtures and for the true law.
\lead{Comparison with the fixed scalar functions.}
Run on the same matrix the deterministic recursion~\eqref{eq:iter} with the true scalar score functions and limiting $u$. At every fixed step the right vectors of the two recursions differ by $o_p(1)$ in norm and the left arrays by $o_p(1)$ in empirical root mean square. Indeed the base transpose requests are identical. Given agreement through the transpose input, including the derivative average, the unnormalized right vectors agree to vanishing error by the operator bound. The norm in the deterministic procedure tends to its prescribed positive $D_i$ before division by~\eqref{eq:se}. Hence the forward inputs and the resulting $y_{i+1}$ agree as claimed. The estimate in~\eqref{eq:variance} tends to $1-r_{i+1}^2$ by the recursion. Apply the mixture calculation with $s=r_{i+1}^2$. The compact convergence and growth bounds, with uniform integrability in probability of the empirical squares from quadratic transport, give agreement of the new score arrays in empirical root mean square and of the average derivatives up to $o_p(1)$. This closes the induction.

Select the candidate with largest fraction of positive signed scores on the validation sample, breaking ties in favor of the latest iterate. If all empirical errors differ from their conditional risks by at most $\eta$, the winning risk is within $2\eta$ of the smallest risk on the list. This returns a vector $\hat e$ with
\begin{equation}\label{eq:estimate}
                           \|\hat e-e\|\ \to\ 0
\end{equation}
in probability, where $e$ is the posterior direction on the \emph{whole} sample. Indeed conditional on the truth and the remaining observations, validation errors differ from true errors by $o_p(1)$ uniformly on the list by Hoeffding's inequality. Each fixed step gives limiting alignment $r_i$, with $r_i\uparrow\sqrt p$, so the selected error cannot exceed $\mathcal R(\sqrt p)$ by a fixed amount with appreciable probability. Apply~\eqref{eq:predict} on the full data to the one selected vector. Strict monotonicity of $\mathcal R$ gives~\eqref{eq:estimate}. This reasoning permits arbitrary later iterates on the list without any control of their dependence on earlier ones. Validation takes at most one additional product per candidate.

\subsection{Enforcing all training constraints without a tuning parameter}\label{sec:algorithmcone}

Return to the full sample, \emph{including} the validation rows. Put $A'=X/\sqrt n$, $J=\lceil\log n\rceil$, $\delta=J^{-1/8}$ and $b=(\kappa+\delta)\mathbf1/\sqrt n$. We first maximize alignment with $\hat e$ approximately, subject to the desired training constraints in root mean square. Then we correct every coordinate. Neither stage needs the scalar distribution or its optimal alignment.
With $M=J^{1/8}$ use the bilinear objective
\[
       \mathcal L(w,y)=\hat e^\top w+y^\top(A'w-b),
       \qquad \|w\|\le1,\quad y\ge0,\quad\|y\|\le M.
\]
Run $J$ simultaneous projected steps of ascent in $w$ and descent in $y$ from zero with step $1/\sqrt J$. Denote by $\bar w,\bar y$ the averages before updates. Then
\[
     \max_w\mathcal L(w,\bar y)-\min_y\mathcal L(\bar w,y)
                   =O_p((1+M^2)/\sqrt J)=o_p(1).
\]
Indeed write $z=(w,y)$ and $G(z)=(\hat e+(A')^\top y,b-A'w)$. For a fixed feasible comparator $z'$ and step size $\tau=J^{-1/2}$, nonexpansion of projection gives
\[
  2\tau\{\mathcal L(w',y)-\mathcal L(w,y')\}
    =2\tau G(z)^\top(z'-z)
    \le \|z-z'\|^2-\|z_{\rm next}-z'\|^2+\tau^2\|G(z)\|^2.
\]
Sum this inequality and drop the final squared distance. Bilinearity of the interaction and the linear terms give the displayed gap for the averages. The resulting bound is the sum of the squared diameters divided by $2\sqrt J$ plus the mean squared gradient norm divided by $2\sqrt J$, giving the result by the operator bound. The first term on the left is at least $l(t_\kappa)-o_p(1)$. To see this, for every fixed strict $t$ in~\eqref{eq:strict} there is a vector of alignment at least $l(t)-o_p(1)$ with $\hat e$ meeting a slightly higher fixed margin, hence feasible for the current $b$ for large $n$, by~\eqref{eq:estimate} and~\eqref{eq:realball}. Send $t$ up to the supremum. The second term on the left is $\hat e^\top \bar w-M\|(b-A'\bar w)_+\|$. Thus
\[
           \hat e^\top \bar w\ge l(t_\kappa)-o_p(1),\qquad
                           \|(b-A'\bar w)_+\|=o_p(1).
\]
For the correction, with high probability and a fixed $c>0$ we have
\[
         \|(A')^\top y\|-y^\top b\ge c\|y\|\qquad (y\ge0).
\]
Indeed choose a single fixed strictly feasible $t$ at a slightly larger fixed margin. In maximizing $y^\top A'w$ over the unit ball restrict to $w=(te+x)/\sqrt{1+t^2}$ with $x\perp e$ in the unit ball. The transferred dual slack~\eqref{eq:robust} gives the assertion after division by $\sqrt{n(1+t^2)}$.

Minimize $L(w)=\|(b-A'w)_+\|^2/2$ on the unit ball from $\bar w$. Each step minimizes the quadratic upper model of $L$ with curvature $K$, by projecting $w-\nabla L(w)/K$ onto the ball. Start with $K=1$ and double as necessary until the trial point has loss at most the model prediction, retaining the accepted $K$ for the next step. This bounds $K$ by $\max(1,2\|A'\|_{\op}^2)$ since $\nabla L$ has Lipschitz constant at most $\|A'\|_{\op}^2$. For $y=(b-A'w)_+$ the dual slack implies
\[
            \max_{\|w'\|\le1}(-\nabla L(w))^\top(w'-w)
         =\|(A')^\top y\|-y^\top b+\|y\|^2\ge c\|y\|.
\]
Compare the update with moving a fraction $\eta$ towards this maximizer. The decrease is at least $\eta c\|y\|-2K\eta^2$. Since $\|y\|$ and $K$ are bounded on the operator event, taking $\eta$ a sufficiently small fixed constant times $\|y\|$ shows that the loss decreases by a fixed fraction. Each step moves by at most $\|A'\|_{\op}\|y\|$, so the total movement is $o_p(1)$ by the initial bound and geometric summation.

Stop when $\|y\|<\delta/(2\sqrt n)$ and normalize $w$. Count both rejected and accepted trials and use a default unit vector if the test has still failed after $J^2$ trials. The number of rejections is bounded on the operator event because the curvature never decreases. A fixed geometric contraction reaches the stopping tolerance in $O(\log n)$ accepted steps since $\log(2\sqrt n/\delta)=O(\log n)$. At success each positive-part coordinate is at most the residual norm, so every signed score before normalization exceeds $\kappa+\delta/2$. The vector is nonzero and normalization can only increase these scores. With high probability the test succeeds within $O(\log n)$ products, all signed margins after normalization exceed $\kappa$, and the alignment with $e$ is at least $l(t_\kappa)-o_p(1)$. By~\eqref{eq:predict} and Theorem~\ref{th:class} this proves Theorem~\ref{th:fast}.\fin
\subsection{When the scalar iteration stalls}\label{sec:barrier}

Monotonicity of the link alone does not guarantee~\eqref{eq:easy}. Here is a smooth example. Fix $0<\delta<1$ and take $b$ large with
\[
           h(g)=1+\delta\{\Phi(g-b)+\Phi(g+b)-1\}.
\]
This is a strictly increasing Gaussian-feature link in the convention $h=2\ell$. Gaussian smoothing replaces $\Phi(g\pm b)$ by $\Phi((\sqrt s\,x\pm b)/\sqrt{2-s})$. Since $1-\delta\le h\le1+\delta$, squaring and integrating the two derivative terms gives
\[
      \frac{J_b(s)}{1+\delta}\le I(s)\le\frac{J_b(s)}{1-\delta},\qquad
      J_b(s)=\frac{\delta^2}{\pi\sqrt{4-s^2}}
                   \left(e^{-b^2/(2+s)}+e^{-b^2/(2-s)}\right).
\]
Indeed $J_b(s)=s^{-1}\int(\partial_x h_s(x))^2\,\dd\gamma(x)$. Thus $I(1/2)/I(1/4)\to\infty$ as $b\to\infty$. Choose $6 I(1/4)<u^2<9 I(1/4)$ outside the countable exceptions. Then $T(1/4)<1/4$, so iteration from zero stays below $1/4$. Yet the scalar objective at $3/4$ exceeds all its values on $[0,1/4]$ for large $b$. The increase of $\Psi$ alone on $[1/2,3/4]$ is at least $I(1/2)/8$ by monotonicity of $I$, whereas the penalty is $O(I(1/4))$. This proves failure of the scalar iteration and leaves open what other fast procedures can do in this example.
\section{Numerical checks}\label{sec:numeric}

Figure~\ref{fig:trade} compares the limiting optimization with finite samples in two examples at $d/n=1/2$. For Gaussian classes of means $\pm v$ use~\eqref{eq:gaussianparam}. For the noisy halfspace, features are standard Gaussian and the sign of their projection on $v$ is independently reversed with probability $0.1$. Conditional on cosine $c$, the test error is $0.1+0.8\arccos(c)/\pi$ by the angular formula for a Gaussian pair. In this example we solve the scalar fixed point and~\eqref{eq:root} by quadrature, integrating the fresh normal in the positive part analytically. A 512-node Gaussian quadrature and a uniform grid on $[-10,10]$ with 3,200 subintervals agree to within $10^{-7}$ on the plotted points. The maximum margin and associated cosine also agree to within $10^{-5}$ with a separate computation using~\eqref{eq:oracle}. These are numerical checks.

For each model we use 32 iid samples with $n=1024$ and $d=512$. The same samples are used for all rules within a model. For known law use the normalized signed sample mean in the location model. For the noisy halfspace use 16 steps of~\eqref{eq:iter} with the known scalar score, rescaled by $1/\sqrt{s}$ at squared overlap $s$, and initial score $\mu$. Positive constant rescaling of each score cancels with $D_i$ in both updates. For the unknown law use Section~\ref{sec:adaptive} with 32 validation rows and seven candidate directions, favoring later iterations in ties.

For each estimated direction $\hat e$ we use a numerical quadratic program to trace the tradeoff. This tests the direction estimate and the geometric characterization. It does not benchmark the running time of the first-order constraint correction in Theorem~\ref{th:fast}. Project $\hat e$ in Euclidean norm onto $Xw\ge h\mathbf1$ for $h=10^{-4},0.05,0.12,0.25,0.5,1$ with known law and for $h=10^{-4}$ also with unknown law. Record the \emph{achieved} minimum margin after normalization. Indeed if $w$ is the exact projection, then $w=\hat e+X^\top y$ with $y\ge0$ and $y^\top Xw=h\mathbf1^\top y$. Every unit $w'$ achieving at least $h/\|w\|$ satisfies
\[
         \hat e^\top w'\le \|w\|-h\mathbf1^\top y/\|w\|
                                      =\hat e^\top w/\|w\|.
\]
For maximum margin project zero at $h=1$ and normalize. We solve the nonnegative dual by L-BFGS-B. The maximum observed violation before normalization was below $6\cdot10^{-7}$. Every normalized fit in this comparison classified all training examples strictly correctly.

\begin{table}[t]
\centering
\begin{tabular}{lrr}
\toprule
Rule & Gaussian classes & Noisy halfspace\\
\midrule
Prediction only, known model & $20.68\ (0.04)$ & $29.15\ (0.13)$\\
Small positive margin, known model & $22.13\ (0.09)$ & $30.71\ (0.17)$\\
Small positive margin, estimated model & $22.31\ (0.09)$ & $31.17\ (0.18)$\\
Maximum margin & $28.32\ (0.15)$ & $34.30\ (0.20)$\\
\bottomrule
\end{tabular}
\caption{Mean conditional test error in percent, with standard errors over samples in parentheses. The first row has no training constraint. The next two use $h=10^{-4}$ before normalization. Fresh error is evaluated analytically from the cosine, without test-set sampling noise.}\label{tab:run}
\end{table}

Table~\ref{tab:run} gives the observations. Relative to maximum margin, the small-margin rule with the known model saved $6.19$ and $3.59$ percentage points respectively with paired standard errors of $0.10$ in each case. With the estimated model it saved $6.01$ and $3.13$ points with paired standard errors $0.10$ and $0.12$. The asymptotic differences between maximum and zero margin are $6.05$ and $3.51$ points. These synthetic examples check the calculations in the stated model. No claim about an empirical advantage on other data is intended.

\subsection{A separate check of the product algorithm}\label{sec:diagnostic}

The correction procedure of Section~\ref{sec:algorithmcone} has a conservative stopping rule. At $n=1024$, $J=7$ and $\delta=J^{-1/8}\simeq0.784$. Success requires a margin exceeding $\kappa+\delta/2\simeq\kappa+0.392$. Even at $\kappa=0$ the buffer alone exceeds both limiting maximum margins in Figure~\ref{fig:trade}.

We ran the full procedure on the same samples, once at zero and once near the limiting endpoint ($0.31$ for the Gaussian classes and $0.20$ for the noisy halfspace). All 128 runs reached the 49-trial cap. To investigate, take any nonnegative weights $a$ summing to one. Every unit vector satisfies
\[
       \min_i X_i^\top w\le a^\top Xw\le\|X^\top a\|.
\]
Normalizing the approximate maximum-margin dual weights to sum to one gave a numerical bound below $\delta/2$ on 31 of the 32 Gaussian samples and all 32 halfspace samples. This calculation uses a separate solver only for diagnosis.

As a follow-up we changed just the buffer to $\delta=n^{-1/2}$. The proof is unchanged since it needs $\delta\to0$ and $\log(1/\delta)=O(\log n)$. The stopping tolerance is now $1/(2n)$. With the same trial cap, 32 of 32 and 21 of 32 runs respectively passed at zero, and none passed at the two larger targets.

We then checked a second stopping rule on the same samples, after seeing these failures. Keep $\delta=n^{-1/2}$. Starting with $\bar w$, stop as soon as $w\ne0$ and $\min_i X_i^\top w>\kappa\|w\|$, and return $w/\|w\|$. For $\|w\|\le1$ this is exactly
\[
               \max_i y_i < \frac{\delta+\kappa(1-\|w\|)}{\sqrt n},
                  \qquad y=(b-A'w)_+.
\]
Indeed the right side is positive, so the positive part can be removed in the comparison. Cancelling $\kappa+\delta$ gives the strict inequalities, which exclude $w=0$. This test reuses $y$ and passes no later than the norm test on the same trajectory. The movement bound in Section~\ref{sec:algorithmcone} applies to every prefix. In particular the alignment before normalization is still at least $l(t_\kappa)-o_p(1)$, positive with high probability. Normalization only improves a positive alignment. Allowing up to $J^3$ trials in place of $J^2$ preserves the high-probability complexity bound since $O(\log n)$ trials suffice.

The entries below count successes out of 32, including a check after the final allowed trial. Both caps count rejected as well as accepted trials.
\begin{center}
\begin{tabular}{@{}lrrrrr@{}}
\toprule
& & \multicolumn{2}{c}{49 trials} & \multicolumn{2}{c}{343 trials}\\
\cmidrule(lr){3-4}\cmidrule(l){5-6}
Model & $\kappa$ & Norm & Direct & Norm & Direct\\
\midrule
Gaussian classes & 0 & 32 & 32 & 32 & 32\\
 & 0.10 & 3 & 32 & 32 & 32\\
 & 0.31 & 0 & 2 & 5 & 13\\
\addlinespace
Noisy halfspace & 0 & 21 & 32 & 32 & 32\\
 & 0.10 & 0 & 23 & 28 & 32\\
 & 0.20 & 0 & 0 & 7 & 14\\
\bottomrule
\end{tabular}
\end{center}
Even the longer run with direct stopping failed on more than half the samples near each endpoint. A failed test need not indicate infeasibility. These follow-up counts describe the stopping rules on the original samples. They supply neither an independent performance estimate nor the constrained markers in Figure~\ref{fig:trade}.
\section{Information in the observed rows}\label{sec:entropy}

We give a proof including non-Gaussian designs to specify exactly which likelihood the replacement uses. The interpolation is a form of adaptive interpolation \citep{bayadaptive,layered}. It is convenient to work with the entropy of the observed law from the null law, in which the marks are iid of law $\pi$ independently of an iid standard Gaussian matrix. Add one optional observation $Y=\sqrt s\,V+g$ with $V=\sqrt d\,v$ and $g$ an independent standard Gaussian vector, pure noise under the null. Write $D_{n,d}(s)$ for this relative entropy, without normalization.
\begin{proposition}\label{prop:entropy}
For every $s\ge0$ we have
\begin{equation}\label{eq:free}
 \lim\frac{D_{n,d}(s)}n=\max_{0\le q<1}
     \left\{\Psi(q)+\frac{u^2}2\big(q+\log(1-q)+s q\big)\right\}.
\end{equation}
The log likelihood divided by $n$ has the same limit in probability under the planted law.
\end{proposition}

\subsection{Concentration in the Gaussian observation}\label{sec:overlap}

The next argument applies more generally to conditionally iid rows with an observed mark and vector or array, rotational equivariance in $v$, an invariant null row, and independent additional noise $g$ as above. Require that for a row density $\ell_v$ given $v$ relative to a null row $U$, the family $\ell_v(U)\log_+\ell_v(U)$ is uniformly integrable across the dimensions and parameters considered. In~\eqref{eq:row} the density at a null input has the fixed law of $h_M(N)$ with independent $M,N$, so finite entropy suffices. This also holds with fixed auxiliary flags and pairs of conditional rows of finite entropy as used below. Write $\langle\cdot\rangle$ for posterior expectation. Superscript zero denotes truth and positive superscripts denote independent posterior draws. Given the observations these are exchangeable. Put $R=v^0\cdot v^1$ and $q_n=\E\langle R\rangle$. If $P$ denotes the log likelihood of all observations divided by $d$, direct differentiation gives
\begin{align}
  \partial_s P&=\langle L\rangle,\qquad
    L=R-\tfrac12+g^\top V^1/(2d\sqrt s),\label{eq:L}\\
  \partial_{ss} P&=d\langle(L-\langle L\rangle)^2\rangle
                  -\langle g^\top V^1\rangle/(4d s^{3/2}) .
\end{align}
Indeed $s$ enters the posterior integral through the candidate exponent
$sV^0\cdot V^1+\sqrt s\,g^\top V^1-sd/2$. Gaussian integration by parts gives
$\partial_s\E P=q_n/2$. This derivative extends to zero from the right and is nondecreasing in $s$, since $q_n$ is the expected squared norm of the posterior mean of $v$, and reducing $s$ is a degradation.

We need $\E|P-\E P|\to0$ uniformly for $s$ in a compact set. Conditional on the truth the rows and $g$ are independent and the conditional mean is constant by rotation. The noise $g$ contributes $O(1/d)$ to the variance by the Gaussian gradient bound. When all row log likelihoods given $v$ are uniformly bounded, replacing one row changes $P$ by $O(1/d)$ and the bounded differences estimate suffices.

For finite entropy the same concentration holds in mean absolute deviation. To see this reveal the rows and the Gaussian vector in order and use the Doob martingale of $P$ conditionally on the truth. A row increment is the conditional expectation of the difference obtained by replacing that row by a fresh conditional copy. In $dP$ this difference is the difference of two log predictive densities relative to a null row, given all other observations. Each has uniformly integrable absolute value over the joint law. Indeed the predictive density $r$ at an independent null input is a conditional average of the density given the truth. Thus $r\log_+ r$ is bounded above by a conditional expectation of a uniformly integrable family. For detail, set $U=\ell_v\log_+\ell_v$ and $V=r\log_+r$ at the independent null input. On $A=\{V>2K\}$ the conditional bound yields
\[
 \E[V\1_A]\le 2\E[U\1_A]-\E[V\1_A]
             \le 2\E[(U-K)_+].
\]
The right side vanishes uniformly. When $\log r>K>1$ we have $V>Ke^K$. On the opposite tail $0<r<e^{-K}$ the predictive contribution is bounded by $Ke^{-K}$ since $-x\log x$ increases up to $e^{-1}$. This controls both tails under the predictive law, even for densities that vanish on a set of positive null probability. This proves uniform integrability for the row increments of the martingale of $dP$, including after the conditional expectations. Truncate each such increment at magnitude $K$ and recenter given its past. The truncated sum has variance $O(nK^2)$ and the remainder has expected absolute value $n\,o_K(1)$. The last Gaussian increment uses the same gradient bound. This proves the claim and the concentration assertion in Proposition~\ref{prop:entropy} once the mean is computed.

On any compact positive $s$ interval,
\begin{equation}\label{eq:overlapconc}
                 \int \E\langle(R-q_n)^2\rangle\,\dd s=o(1).
\end{equation}
We will also use this with $s=s(b)$ increasing by at least the change in $b$, integrating in $b$, if an additional parameter of the rows simultaneously makes them more informative in the sense of degradation. The concentration just proved should then be uniform for the family, as it is for uniformly bounded log densities.

Here are details for the ordered version. Integration of $\E\partial_{ss}P$ along the path is bounded by the total increase of $q_n/2$, by monotonicity in both parameters. This follows also by taking positive difference quotients in $s$ alone, bounding by the differences along the path and applying Fatou on interior intervals. Hence the integrated posterior variance of $L$ is $O(1/d)$. For the fluctuations of $\langle L\rangle$, the function $P-\|g\|\sqrt{s/d}$ is convex in $s$ by the displayed second derivative. Bound its derivative between slopes at step $\eta$ to either side, holding the row parameters fixed. Their mean absolute fluctuations are $o(1)/\eta$ by concentration. The spread of the deterministic slopes integrated in $b$ is $O(\eta)$ by the same monotone path comparison applied to $q_n$ and smoothness of the deterministic correction. Endpoint strips cost $O(\eta)$ by the first derivative bounds in expectation. The correction derivative concentrates as well. Taking the dimension limit then $\eta\downarrow0$ gives integrated mean absolute concentration, hence mean square concentration by the fourth moment bound in~\eqref{eq:L}. Finally integration by parts gives
\[
   \E\langle LR\rangle=\E\langle R^2\rangle
            -\tfrac12\E\langle R(v^1\cdot v^2)\rangle
                     \ge\tfrac12\E\langle R^2\rangle
\]
by exchangeability and Cauchy--Schwarz. Thus the variance of $R$ is at most four times that of $L$ including both sources of randomness.
\subsection{The entropy formula}

First take $h_m$ smooth and bounded above and below by strictly positive constants with bounded derivatives through order four. The density of $B_q$ given $M$ relative to $\gamma$ is
\[
     h_{m,q}(b)=\E_N h_m(\sqrt q\,b+\sqrt{1-q}\,N).
\]
Write $f_q(m,b)=\partial_b\log h_{m,q}(b)$. For $0<q<1$,
\begin{equation}\label{eq:entropyder}
       \Psi'(q)=\frac{\E f_q(M,B_q)^2}{2q},
   \qquad \Psi''(q)=\frac{\E(\partial_b f_q(M,B_q))^2}{2q^2}.
\end{equation}
Indeed with $q=e^{-2t}$ each density solves $\partial_t h=h''-b h'$ in these coordinates. Differentiating $\int h\log h\,\dd\gamma$ gives $-\int h f^2\,\dd\gamma$ by parts. Differentiating the last integral without the minus sign gives $-2\int h(f^2+(f')^2)\,\dd\gamma$, using $\partial_t f=f''-b f'-f+2ff'$. This proves both identities. In particular $\Psi$ is convex with bounded derivative here.

For $0\le r\le t\le1$ interpolate the row likelihood under the null by using an additional independent standard Gaussian $C_i$ in each row. The likelihood for candidate $v$ becomes
\[
       H_{M_i,t,r}(\sqrt{1-t}\,X_i^\top v+\sqrt r\,C_i),
   \qquad H_{m,t,r}(x)=\E_N h_m(x+\sqrt{t-r}\,N).
\]
The channel for $V$ has strength $S$. Each row likelihood integrates to one for every candidate. Let $D$ denote the relative entropy of the observations divided by $n$ and set
\[
       \Lambda=\frac1n\sum_i L_i(v^1)L_i(v^2),\qquad
       L_i(v)=(\partial_x\log H_{M_i,t,r})(\sqrt{1-t}\,X_i^\top v+\sqrt r\,C_i).
\]
Write $R_{12}=v^1\cdot v^2$, $u_n^2=d/n$. Along a path $r(t),S(t)$ the derivative is
\begin{equation}\label{eq:sum}
           D'=\tfrac12\E\langle (r'-R_{12})\Lambda\rangle
                         +\tfrac12 u_n^2 S' q_n .
\end{equation}
To verify the row terms write $D=n^{-1}\E_0 J\log J$, where $J$ is the prior integral of the joint likelihood under the null. At fixed $S$ differentiate the Gaussian inputs in each row. Their covariance derivative at two candidates is $r'-v^1\cdot v^2$. The second derivatives acting on the same row factor in $J$ cancel the explicit derivative $(1-r')H''/2$ by the heat equation. The terms from the second derivative $1/J$ of $J\log J$ give precisely the two posterior factors in~\eqref{eq:sum} after weighting by $J$. Equivalently differentiate the finite-dimensional noises $X_i,C_i$ and integrate each coordinate by parts. All derivatives are integrable for fixed $n,d$ by the bounds on $h$ and Gaussian moments. The formulas extend to the boundary by continuity. The side term is~\eqref{eq:L}.

At $t=1$ the endpoint equals
\[
            \Psi(r)+u_n^2\psi(S)+o(1),\qquad
            \psi(S)=\tfrac12(S-\log(1+S))
\]
uniformly on compact strength intervals. Indeed the rows decouple, and the norm of $Y$ divided by $\sqrt d$ tends to $\sqrt{1+S}$. Integrate the likelihood over its angle with the candidate. The limiting normalized log integral per coordinate is
\[
       -S/2+\max_{|z|<1}\big\{\sqrt{S(1+S)}\,z
                                     +\tfrac12\log(1-z^2)\big\}=\psi(S)
\]
by the sphere density and elementary Laplace bounds. A linear bound in $\|Y\|/\sqrt d$ gives convergence of expectations and the derivative bound gives uniformity.

Start at $r(0)=0$, $S(0)=s+b$, $b\in[\delta,2\delta]$. At fixed $t$ increasing $r$ increases information since one can degrade $C_i$ by an independent Gaussian channel to recover any smaller $r$. This follows directly by conditioning the null Gaussian pair on its degraded coordinate. Thus $q_n$ increases weakly in both $r$ and $S$. Take
\[
     r'=q_n,\qquad S'=\lambda(q_n),\qquad
     \lambda(q)=\min\{K,(q/(1-q)-s)_+\}
\]
with $K>2\sup\Psi'/u^2$ and $\lambda(1)=K$. This deterministic flow is ordered in $b$ and $S$ increases by at least the change in $b$. Indeed the velocities are nondecreasing in each coordinate. Existence, uniqueness and comparison follow by local Lipschitz continuity for fixed dimension. Derivatives in $r$ down to zero can be bounded by the same Gaussian integration by parts as above, now differentiating a finite product of posterior averages. The strictly positive lower bound on each row factor and bounded derivatives suffice, and $S$ stays in a compact positive interval. The velocities preserve $0\le r\le t$.

Integrate~\eqref{eq:sum} in time and average over $b$. By boundedness of $\Lambda$ and~\eqref{eq:overlapconc} the first term contributes $o(1)$. Jensen's inequality at the endpoint for $\Psi,\psi$ bounds the initial value above by
\[
   \max_{0\le q\le1}\left\{\Psi(q)+u^2\psi(s+\lambda(q))
                                       -u^2\lambda(q)q/2\right\}+O(\delta)+o(1).
\]
On the unclipped interval this is the desired expression in~\eqref{eq:free}. Below that interval it is nondecreasing and above it strictly decreasing. This proves the upper bound.

For the lower bound choose any $q\in[0,1)$ and instead set
\[
               r'=q,\qquad S'=\E\langle\Lambda\rangle/u_n^2 .
\]
This velocity is nonnegative and nondecreasing in $S$. In fact its numerator is the expected squared norm divided by $n$ of the posterior projection of the vector $L_i(v^0)$, whose law with the rows is independent of $S$. The same boundedness and comparison apply. By~\eqref{eq:overlapconc} the integrated derivative now equals $u_n^2 q(S(1)-s-b)/2$ up to vanishing averaged error. Use
\[
      \psi(S(1))-q(S(1)-s)/2
                     \ge (q+\log(1-q)+sq)/2
\]
at the endpoint. Let $\delta$ decrease to zero, using the initial derivative bound. Maximizing over $q$ proves equality.
\subsection{Passing to finite entropy}\label{sec:common}

Approximate $h_j$ in $L^1(\gamma)$ by densities as in the preceding proof, preserving symmetry when present, with $h_j^{(k)}\log_+ h_j^{(k)}$ uniformly integrable. For example first truncate above, mix with a positive constant and normalize, then use the Gaussian smoothing $q\uparrow1$ at each fixed truncation. Smoothing converges in $L^1(\gamma)$ by approximation by bounded continuous functions, and preserves uniform integrability by conditional Jensen. Choose the approximation so the second moments converge as well. This is possible by truncation and the exact second moment formula for Gaussian smoothing.

Here and below we couple two such row models, including the original, as follows. Given the mark use the pointwise minimum of the scalar densities as common part. Use a flag, with probability $\delta_j$ of disagreement equal to the missing mass, independently of the direction. On agreement take identical rows from the normalized common density with independent Gaussian coordinates off $v$. On disagreement take two conditionally independent rows with the normalized remaining densities and independent Gaussian coordinates off $v$. Put $\delta_*=\sum_j\pi_j\delta_j$. The conditional entropies of the two disagreement rows relative to pure Gaussian, multiplied by their probabilities and averaged over the marks, are $o_k(1)$. Indeed for a remainder $r$ the contribution is $\int r\log r\,\dd\gamma-\delta_j\log\delta_j$. The positive part of the integral tends to zero by uniform integrability and $r\to0$ in measure. Null probabilities require no conditional choice.

Revealing the flags changes the entropy of all observations relative to the corresponding null by at most $n H_2(\delta_*)$, where $H_2$ is binary entropy and the null uses the same flag law given the marks. Indeed the expected relative entropy of the conditional flags given the observed data from their null law is conditional mutual information, bounded by the entropy of the flags given the marks. With flags revealed the observed common rows have identical law in the two experiments. Adding the differing rows changes entropy by at most $n\,o_k(1)$ by the chain rule and conditioning on the truth for the upper bound. Thus the two normalized entropies differ by $o_k(1)$ uniformly in dimension and side strength. The same reasoning for a scalar row after the Gaussian channel proves uniform convergence of $\Psi$ on $[0,1]$, by data processing. This proves Proposition~\ref{prop:entropy}.\fin

The identities for the first derivative in~\eqref{eq:entropyder} and the first-order condition will be used also at finite entropy. For $0<q<1$ the smoothed density is positive smooth and
\[
          f_q(M,B_q)=\frac{\sqrt q\,\E[G\mid M,B_q]-q B_q}{1-q}.
\]
This follows by differentiating the conditional Gaussian density. The posterior scalar means converge locally uniformly as $h^{(k)}\to h$ above and $q_k\to q$ in the interior. Indeed the Gaussian kernels and the kernels multiplied by the scalar input are uniformly bounded there on compact sets of outputs. Their denominators are bounded away from zero on such sets in the limit. The squared means are uniformly integrable by conditional Jensen and the converging second moments of the inputs. Thus the first derivatives in~\eqref{eq:entropyder} converge locally uniformly to the displayed expression for $\Psi'$ there. This proves the asserted identity and at $p>0$ gives $a=u^2p^2/(1-p)$. The derivative of $\E[G\mid M,B=b]$ in $b$ is $\sqrt p\,\Var(G\mid M,B=b)/(1-p)>0$. These calculations also show that at a unique maximizer $p>0$, the lists of scalar variables in~\eqref{eq:marks} for the approximations converge in law and in second moments to the desired list. Indeed maximizers converge by uniform convergence, compactness away from one and uniqueness.
\section{Recovering the fitted axis without a side observation}\label{sec:predict}

The right derivative of~\eqref{eq:free} at zero can overstate how well one can recover an oriented vector. For example the actual posterior mean vanishes identically for a symmetric channel. The auxiliary observation below will distinguish directions along a line. The next-row test determines whether the original data also distinguish them. We resolve this by comparing the two predictive distributions of a single extra row.

For fixed dimension and strength $s$ the successive differences of $D_{n,d}(s)$ in $n$ are nondecreasing. Indeed by the chain rule the next difference is the expected entropy of the next-row predictive distribution from the null row. More observations can only increase this quantity by conditional Jensen and exchangeability. If $s_n\to0$ and the maximum in~\eqref{eq:optp} is unique,
\begin{equation}\label{eq:predictent}
         D_{n+1,d}(s_n)-D_{n,d}(s_n)\ \longrightarrow\ \Psi(p).
\end{equation}
Bound the difference between secants with $\lfloor\epsilon n\rfloor$ rows added or removed, at the same side strength and dimension. At $\lfloor xn\rfloor$ rows the entropy divided by $n$ tends to
\[
         \max_{0\le q<1}\{x\Psi(q)+u^2(q+\log(1-q))/2\}
\]
by Proposition~\ref{prop:entropy} and the bound $d/2$ on the derivative in $s$. Its derivative at $x=1$ is $\Psi(p)$ by uniqueness.

Take $s_n\to0$ through positive values sufficiently slowly that under this additional side observation $\E\langle(R-p)^2\rangle\to0$. For clarity one can choose $s_n$ in intervals $[\epsilon,2\epsilon]$, first using~\eqref{eq:overlapconc} for each fixed $\epsilon$. The expected overlap there tends to $p$ in successive limits uniformly on the interval. This follows by bracketing the derivative of $D_{n,d}$ by secants at zero, $\epsilon$ and $3\epsilon$, since the right derivative of the limiting expression at zero is $u^2p/2$. A diagonal choice suffices.

Denote the posterior moments with the side observation by $m_s,A_s$. Then
\begin{equation}\label{eq:sideaxis}
         \|m_s\|^2=p+o_p(1),\qquad
                \|A_s-m_s m_s^\top\|_F=o_p(1).
\end{equation}
The first follows by conditional averaging. For the second, $\E\|A_s\|_F^2=\E\langle R^2\rangle\to p^2$ and $A_s-m_s m_s^\top$ is positive semidefinite. Consequently if $p=0$ then $\E\|A\|_F^2\to0$ by the tower property, which proves the prediction assertion in this case.

Take $p>0$ and put $e_s=m_s/\|m_s\|$. The density of the next row relative to a null row $(j,x)$ given all the observations including the auxiliary one is
\[
                  r_s(j,x)=\langle h_j(x^\top v^1)\rangle.
\]
In expected $L^1$ under the null row this is within $o(1)$ of
\begin{equation}\label{eq:fresh}
                         h_{j,p}(x^\top e_s).
\end{equation}
First verify this with each $h_j$ in the last two displays replaced by a bounded continuous function, keeping the actual posterior. Under a fresh standard Gaussian $x$ the three projections onto $v^1,v^2,e_s$ are Gaussian with covariance given by their Gram matrix, conditional on these vectors. The off-diagonal entries converge in probability to $p,\sqrt p,\sqrt p$ respectively by overlap concentration and conditional averaging. Hence at the limit the first two projections are conditionally independent given the third, each with mean $\sqrt p$ times it and variance $1-p$. Expanding the square of the difference and integrating proves mean square convergence. Approximation in $L^1(\gamma)$ proves the assertion, since every unit vector gives a standard normal projection on a fresh null row.

By~\eqref{eq:predictent} the expected relative entropy from this full predictive distribution to the predictive distribution \emph{without} the side observation tends to zero. This is precisely the difference of the two entropy increments by the tower property. Thus~\eqref{eq:fresh} is within $o(1)$ in expected $L^1$ of a function of the original observations, by Pinsker's inequality. Sample two auxiliary observations independently given just those original observations. Their directions $e_s,e_s'$ give vanishing expected $L^1$ difference between the functions in~\eqref{eq:fresh}.

This distance is a continuous function of $e_s^\top e_s'$ by the bivariate Gaussian formula and $L^1$ approximation. It cannot vanish in the open interval $(-1,1)$, since a nondegenerate bivariate Gaussian has a positive density and at least one $h_{j,p}$ is nonconstant. Nor can it vanish at $-1$ unless all the conditional laws are symmetric. Here Gaussian smoothing with $p>0$ preserves nonconstancy and detects asymmetry by injectivity on laws, as seen from characteristic functions. We have proved
\[
        \|e_s e_s^\top-e_s'e_s'^\top\|_F\to0
\]
in mean square, with $\|e_s-e_s'\|\to0$ in the asymmetric case.

Apply the conditional variance identity to~\eqref{eq:sideaxis} and use $\E[A_s\mid M^n,X]=A$. It follows that $\|A-p e_s e_s^\top\|_F\to0$ in mean square. In the asymmetric case also $\|m-\sqrt p\,e_s\|\to0$ in mean square. Consequently the observable direction of Section~\ref{sec:model} satisfies $\|A-p ee^\top\|_F\to0$, since in the symmetric case the leading eigenline is separated by a limiting gap $p>0$. Moreover $v^\top e_s\to\sqrt p$ in probability by overlap concentration. This proves $v^\top e\to\sqrt p$ with the specified orientation. To see the last step fix the data and algorithmic randomness and put $r=w-(w^\top e)e$. If $\tilde v$ is the oriented truth, then $(r^\top\tilde v)^2=(r^\top v)^2$, regardless of the sign used. Its conditional mean is $r^\top A r\le\|A-p ee^\top\|_F$, since $\|r\|\le1$. Consequently
\[
  \E(w^\top\tilde v-\sqrt p\,w^\top e)^2
   \le 2\E(e^\top\tilde v-\sqrt p)^2+2\E\|A-p ee^\top\|_F\ \to\ 0
\]
by boundedness. This proves~\eqref{eq:predict} for the selected rule.

\subsection{Comparing axes under a small change of law}\label{sec:compareaxis}

In the coupling of Section~\ref{sec:common}, let the approximating channel have a unique maximizer $p_k$ with $p_k\to p>0$. We can and do keep the symmetry type the same for large $k$. The fitted axes of the two experiments satisfy, in the successive dimension and approximation limits,
\begin{equation}\label{eq:axischange}
                     \|e-e^{(k)}\|=o_p(1)
\end{equation}
after coupling the random signs in the symmetric case. Here the observed matrices may differ in many entire rows.

To prove this, give both experiments and all flags to an observer. Denote its entropy with side strength $s$ by $D^+(s)$, using the augmented null that repeats common rows and uses independent null rows on disagreements. Then
\[
             0\le D^+(s)-D_{n,d}(s)\le n\,o_k(1)
\]
uniformly. Indeed reveal the flags and then add the new disagreement rows as in Section~\ref{sec:common}. Let $A^+,m^+$ be its posterior moments at zero strength. For fixed $k$ the rows with the two measurements and the flags are iid given $v$ with finite conditional entropy and the same rotational symmetry. Apply~\eqref{eq:overlapconc} on $[\epsilon,2\epsilon]$ to these rows. The expected overlap there is bounded above by $2(D^+(3\epsilon)-D^+(2\epsilon))/(d\epsilon)$, whose upper limit as $n$, then $k$ tend to infinity and then $\epsilon\downarrow0$ is at most $p$. The posterior second moment at zero strength is a conditional expectation of that at positive strength. Therefore
\[
     \limsup_k\limsup_n \E\|A^+\|_F^2\le p^2,\qquad
     \limsup_k\limsup_n \E\|m^+\|^2\le p.
\]
For the first inequality use $\E\|A_s^+\|_F^2=\E\langle R^2\rangle_s^+$ and average over the interval. Each separate experiment already attains the first bound in the successive limits, and in the asymmetric case also the second. By orthogonality of conditional projections each separate moment attaining its bound approaches the corresponding joint moment in mean square. This proves~\eqref{eq:axischange}, using the gap in the symmetric case and a common random orientation there.
\section{What the fitted scores reveal about individual rows}\label{sec:cavity}

We first identify the fitted column and establish a prediction rule for latent row values. Write $z_e=Xe$. For a bounded continuous $\chi(j,g)$ put
\[
        k(j,\zeta)=\E[\chi(M,G)\mid M=j,\zeta],
\]
using the scalar law in~\eqref{eq:marks}. This function is continuous in the interior of the range of $\zeta$ for each mark by the Gaussian formula. Use any bounded measurable extension to the complement, continuous at points of the open range. At $p=0$ omit $\zeta$ and use $k(j)=\E[\chi(M,G)\mid M=j]$.

\begin{proposition}[Fitted column and row prediction]\label{prop:rows}
At $p>0$ the empirical law of $(M_i,z_{e,i})$ tends in probability in quadratic transport to $\Law(M,\zeta)$. With the orientation of Section~\ref{sec:model}, for any data-based vector $c$ of norm at most $\sqrt n$,
\begin{equation}\label{eq:rowpred}
    \frac1n\sum_i c_i\big\{\chi(M_i,G_i)-k(M_i,z_{e,i})\big\}
                       \ \longrightarrow\ 0
\end{equation}
in probability, with the indicated omissions at $p=0$.
\end{proposition}

\lead{Leaving out a pair.}
Withhold rows 1 and 2 and denote by a minus superscript the moments, direction and posterior based on all other rows. The limiting results of Section~\ref{sec:predict} hold for this posterior. In particular $\|A-A^-\|_F\to0$ in mean square because its expected squared norm is the difference of the two squared norms in expectation, each tending to $p^2$. For asymmetric laws the same applies to $m,m^-$. Thus when $p>0$, $e,e^-$ are close up to a common sign in the symmetric case, and close as vectors in the asymmetric case.

First draw the two withheld rows from the null, independently of the other rows. Call them $(j_i,x_i)$, $i=1,2$, and set $b_i=x_i^\top e^-$ if $p>0$. Use the orientation relative to $e^-$ for a posterior sample $v'$ from the reduced experiment, denoting the oriented sample by $\tilde v'$. In particular in the symmetric case $h_j(x^\top v')=h_j(x^\top\tilde v')$. For any two independent samples the inner product of their oriented versions tends to $p$ and their inner products with $e^-$ tend to $\sqrt p$. Indeed the posterior second moment off $e^-$ has vanishing Frobenius norm, so the squared inner product of the orthogonal parts tends to zero in mean, and the individual alignments follow from Section~\ref{sec:predict}. For $p=0$ omit the axis and orientation, and the inner product tends to zero.

Consequently for integrable test functions $a_j$ with respect to $\gamma$,
\begin{equation}\label{eq:cavity}
 \left\langle\prod_{i=1}^2 a_{j_i}(x_i^\top\tilde v')\right\rangle^-
 -
 \prod_{i=1}^2\E_N a_{j_i}(\sqrt p\,b_i+\sqrt{1-p}\,N)
               \ \longrightarrow\ 0
\end{equation}
in mean absolute value under this sampling. At zero omit $b_i$. This follows first for bounded continuous functions by squaring and conditioning on the Gram matrix as for~\eqref{eq:fresh}. The two fresh rows are independent under the null. For the extension approximate in $L^1$ and telescope the product using this independence. One may insert a factor $(e^-)^\top\tilde v'$ in the posterior average and $\sqrt p$ in the scalar expression when $p>0$, by the same argument.

The actual law of the two added rows relative to these null rows has density the posterior average in~\eqref{eq:cavity} for $a_j=h_j$. Its $L^1$ approximation by the product of $h_{j_i,p}(b_i)$ implies that the two $(j_i,b_i)$ approach independent copies of $(M,B)$ in total variation, with $b_i$ dropped at zero. The densities are uniformly integrable, so all convergence in probability just obtained transfers to the actual law. For posterior predictions after the addition, divide~\eqref{eq:cavity} with $a_j=h_j$ times a desired test by the same relation for $h_j$. This is valid in probability because the limiting denominator is positive. The two functions may of course differ between the withheld rows. Hence for bounded continuous tests of the oriented hidden coordinates, the posterior after the addition predicts the product of their scalar conditional means given their respective $(j_i,b_i)$, with vanishing error. The orientation so far uses $e^-$.

\lead{Recovering the fitted scores.}
For $p>0$ let $\sigma$ be the sign aligning $e$ to $e^-$ if necessary and one in the asymmetric case. From the same prediction with one linear function and the extra overlap factor,
\[
       x_i^\top A e^-=\sqrt p\,\E[G\mid M=j_i,B=b_i]+o_p(1).
\]
Indeed the product $(x_i^\top v')((e^-)^\top v')$ is invariant under simultaneous reversal. We can replace $\sigma e^-$ by $e$ on the left with the corresponding sign change, since $\|Ax_i\|^2\le x_i^\top A x_i$ has bounded expectation by conditional averaging and the scalar second moment. In the symmetric case $Ae=(p+o_p(1))e$. In the asymmetric case the simpler one-factor prediction gives $x_i^\top m=\E[G\mid M=j_i,B=b_i]+o_p(1)$ and $\|m\|\to\sqrt p$. Thus in either case
\begin{equation}\label{eq:twoscores}
       z_{e,i}=\frac{\sigma}{\sqrt p}\E[G\mid M=j_i,B=b_i]+o_p(1)
                     \qquad (i=1,2).
\end{equation}
The sign can depend on both withheld rows. Make this dependence explicit by taking $\sigma$ to be the sign of $e^\top e^-$ in the symmetric case, resolving zero positively. No step below conditions the withheld rows on this sign. In the symmetric case evaluate an even test of the fitted column separately from an odd test, keeping the mark. The even test has convergent empirical mean in mean square by the pair calculation and exchangeability. For the odd test its empirical mean has vanishing second moment because the common sign cancels from the product on the two rows and the limiting scalar law is symmetric given each mark. This proves weak convergence. For quadratic transport use $z_{e,i}^2\le C x_i^\top A x_i$ on an event of probability tending to one, using the eigenvalue or the posterior mean bound respectively. The latter quadratic forms are uniformly integrable by conditional Jensen applied to $G_i^2$. Exchangeability and truncation suffice.

The probability that orienting a full posterior sample by $e$ differs from orienting by $e^-$ and then multiplying by $\sigma$ tends to zero. This uses the nonzero limiting magnitude of its alignment and $\|e-\sigma e^-\|\to0$. Apply the two-row prediction to the product of the two residuals in braces in~\eqref{eq:rowpred}. It has conditional expectation tending to zero in probability, using~\eqref{eq:twoscores}, continuity on the scalar support of full measure and the fact that $\zeta$ determines $B$ given the mark. For the random sign apply the calculation separately to $\chi(j,g)$ and $\chi(j,-g)$. The scalar conditional law is symmetric under simultaneous reversal of $B,G$ within each mark. Thus each fixed choice has a residual product prediction tending to zero. The absolute prediction error for the data-selected choice is bounded by the sum of the two absolute errors, plus the vanishing orientation mismatch term. At $p=0$ the same product conclusion was obtained directly. Thus the conditional second moment matrix of the residual vector divided by $n$ tends to zero in expected squared Frobenius norm, by exchangeability and boundedness, including the negligible diagonal. Conditional Cauchy--Schwarz proves~\eqref{eq:rowpred}.\fin
\subsection{The tangent equation for smooth channels}\label{sec:tangent}

Take the smooth class of Section~\ref{sec:entropy} and $p>0$. In this case define
\[
        f(j,b)=f_p(j,b),\quad \beta=(1-p)/p,\quad
      \zeta=B+\beta f(M,B),\qquad H(M,\zeta)=f(M,B).
\]
The coordinate change has derivative $1+\beta\partial_b f$ bounded above and bounded away from zero. Indeed it equals $\Var(G\mid M,B)/(1-p)$, and this conditional law has a bounded density ratio in both directions to the Gaussian with mean $\sqrt p B$ and variance $1-p$. Hence $H$ is globally defined and bounded with bounded first two derivatives. The fitted direction obeys
\begin{equation}\label{eq:tangent}
              \left\|P_e^\perp X^\top H(M^n,Xe)/n\right\|=o_p(1).
\end{equation}

To see this let $\ell_i(v')=(\log h_{M_i})'(X_i^\top v')$. For the full posterior use the weight $w(v')=1$ in the asymmetric case and $w(v')=(e^\top v')/\sqrt p$ otherwise. In empirical root mean square,
\[
          \langle w(v')\ell_i(v')\rangle
                       = H(M_i,z_{e,i})/\sqrt p+o_p(1).
\]
Indeed apply the two-row prediction to the log derivative. Its scalar mean given $M,B$ is $f(M,B)/\sqrt p$ by differentiating the smoothed density. In the symmetric case the derivative is odd and $w$ implements the orientation with vanishing mean absolute error, by $|e^\top v'|\to\sqrt p$. This gives the assertion for any fixed row, hence for the list by boundedness and exchangeability.

Integrate by parts on the unit sphere with the posterior density times $w$. This gives
\[
 (d-1)\langle w v'\rangle
    = \left\langle w(I-v'v'^\top)X^\top\ell(v')+\nabla_{\!S}w\right\rangle ,
\]
where $\nabla_{\!S}$ denotes the spherical gradient with data and $e$ fixed. Indeed the divergence of the projection of any constant vector $a'$ onto the tangent space is $-(d-1)v'^\top a'$. The left side is parallel to $e$ in both cases. In the right side divided by $n$ the spherical gradient contributes $o(1)$, while $(v')^\top X^\top\ell(v')/n$ can be replaced under the average by the constant $\E[G(\log h_M)'(G)]$ with $o_p(1)$ error. This follows by exchangeability of the posterior sample and truth and the iid law at the truth. The remaining scalar multiple of $\langle wv'\rangle$ is parallel to $e$. Since $\|X\|_{\op}/\sqrt n$ is bounded in probability by~\eqref{eq:row}, projection proves~\eqref{eq:tangent}.
\section{How much volume does a fitted direction occupy?}\label{sec:volume}

We continue with a smooth channel and assume temporarily that $p>0$ is unique and has strictly negative second derivative of the objective in~\eqref{eq:optp}. The tangent equation~\eqref{eq:tangent} gives a small gradient. At a fixed direction, conditioning on this gradient and the fitted column leaves a Gaussian matrix off two axes. The difficulty is that the actual direction was selected from the matrix. We account for selection by a volume estimate. The estimate only needs an upper bound on a clipped determinant and allows Hessians of either sign.

Use $f_b=\partial_b f(M,B)$ and write
\[
      T=\partial_z H(M,\zeta)=\frac{f_b}{1+\beta f_b},\qquad
      \lambda=\E[\zeta F],\qquad
      L(y)=u^2/y+\E\frac{T}{1-yT}.
\]
As $\E[B F]=\E[B^2]-1$ and $\E f_b=\E[B F]-a$ by parts, we have
\begin{equation}\label{eq:markident}
   \lambda=\E f_b+(1+\beta)a=L(\beta),\qquad
   L'(\beta)=-u^2/\beta^2+\E f_b^2<0
\end{equation}
by the first and second derivative tests in~\eqref{eq:entropyder}. Here $(1+\beta)a=u^2/\beta$. The function $T$ is bounded and $1-\beta T$ uniformly positive, including over all arguments. Choose $\beta'>\beta$ sufficiently close that $1-\beta'T$ is uniformly positive and $L'(\beta')<0$. Then $L$ is strictly decreasing on $(0,\beta']$ because $y^2L'(y)$ is nondecreasing there.

\subsection{A determinant with signed weights}\label{sec:signed}

For a symmetric matrix $A'$ let $\mathcal J_c(A')=n^{-1}\sum_i\log\max(c,|\lambda_i(A')|)$. Fix $0<c<(\lambda-L(\beta'))/4$. Suppose $T_n$ are deterministic diagonal $n$ by $n$ matrices with entries in a common bounded interval containing the values of $T$, on which $1-\beta't$ is uniformly positive. Suppose their empirical distributions tend to the law of $T$. For an $n$ by $(d-1)$ standard Gaussian matrix $W$,
\begin{equation}\label{eq:det}
  \mathcal J_c(\lambda I-W^\top T_n W/n)\ \longrightarrow\
    J=u^2\log(u^2/\beta)+\E\log(1-\beta T)+\beta\E f_b
\end{equation}
with failure at any fixed tolerance of probability $\exp(-\Omega(n^2))$.
Here is a proof requiring no assertion about isolated eigenvalues. Write $C=W^\top T_n W/n$. With probability tending to one its spectrum and those of all its one-row deletions lie in a fixed interval $[-K,K]$ by the Gaussian operator norm bound. At large fixed $l>K$ let $y_n(l)=\tr(lI-C)^{-1}/n$. Then
\[
    l y_n(l)-(d-1)/n=\frac1n\sum_i\frac{t_i h_i}{1-t_i h_i},\quad
    h_i=\frac{w_i^\top(lI-C_i)^{-1}w_i}{n},\quad
    C_i=C-t_i w_i w_i^\top/n
\]
for rows $w_i^\top$ and weights $t_i$. This follows by the rank-one inverse formula. Uniformly in $i$, $h_i=y_n(l)+o_p(1)$ by conditional concentration of the bounded Gaussian quadratic forms and interlacing. Impose the spectral cutoff on $C_i$ before conditioning, which is allowed by independence. Take $l$ sufficiently large that all denominators are bounded away from zero on the norm event. Since $y_n(l)$ is small positive there, bounded away from zero for fixed $l$, every subsequential limit solves $L(y)=l$ on the small branch. This proves convergence to its unique value.

Thus the spectral measures normalized by $n$ converge weakly in probability to a compactly supported measure $\xi$ of mass $u^2$. Indeed take a further subsequence with simultaneous almost sure convergence for a countable set of large $l$ with an accumulation point, and use uniqueness of the Stieltjes transform. On $(L(\beta'),\infty)$ the inverse branch $y(l)$ is real analytic with analytic extensions to neighborhoods of all interior points by $L'<0$. It agrees with the transform $\int(l-x)^{-1}\dd\xi(x)$ at large $l$. By continuing along this interval in overlapping disks, on their upper halves the extensions agree with that transform. Stieltjes inversion then shows that $\xi$ has no mass in the interval. Thus clipping is inactive on the limiting support at $\lambda$. For $l\ge\lambda$,
\[
 \int\log(l-x)\,\dd\xi(x)=
    u^2\log(u^2/y(l))+\E\log(1-y(l)T)+l y(l)-u^2 .
\]
Indeed both sides have derivative $y(l)$ and equal $u^2\log l+o(1)$ at infinity. Taking $l=\lambda$ proves convergence in probability in~\eqref{eq:det}.

Finally on $\|W\|_F\le K'n$ the clipped normalized trace is $O(1/n)$-Lipschitz in Frobenius norm. To see this use the $1/c$ scalar Lipschitz bound and the eigenvalue perturbation inequality in trace norm, with
\[
 \|W^\top T_nW-\tilde W^\top T_n\tilde W\|_*
       \le \|T_n\|_{\op}(\|W\|_F+\|\tilde W\|_F)\|W-\tilde W\|_F,
\]
where $\|\cdot\|_*$ is the nuclear norm. A Lipschitz extension and Gaussian concentration about its median give the claim since the cutoff itself has failure probability $\exp(-\Omega(n^2))$ for large fixed $K'$.
\lead{Uniformity for the actual matrix.}
For any unit $q$ use an orthonormal basis $Q$ of $q^\perp$ and let
\begin{align*}
      z_q&=Xq,\qquad H_q=H(M^n,z_q),\qquad
      g_q=Q^\top X^\top H_q/n,\qquad \lambda_q=z_q^\top H_q/n,\\
      C_q&=Q^\top X^\top\diag(\partial_z H(M^n,z_q))XQ/n .
\end{align*}
Write $\mu_q$ for the empirical law of $(M_i,z_{q,i})$ and $\nu=\Law(M,\zeta)$, with the product distance using the discrete metric on marks. For every $\epsilon>0$ there is $\delta>0$ such that with high probability
\begin{equation}\label{eq:uniform}
    W_2(\mu_q,\nu)<\delta \quad\Longrightarrow\quad
      \mathcal J_c(\lambda_q I-C_q)\le J+\epsilon
                     \quad\text{simultaneously for all unit }q.
\end{equation}
Under the null, for fixed $q$, condition on $M^n,z_q$. Then $XQ$ is independent standard Gaussian. The mark test controls the difference between $\lambda_q$ and $\lambda$ and gives weak closeness of the derivative law, by boundedness and continuity. The median convergence in~\eqref{eq:det} is uniform at the chosen tolerance for sufficiently close derivative laws, by the sequential criterion. The concentration bound is uniform as well. Use a fixed fine net, on $\|X\|_{\op}\le K\sqrt n$ for $K$ large. The mark law and $\lambda_q$ change by $O_K(\|q-q'\|)$. Rotate the bases by a rotation of operator distance $O(\|q-q'\|)$ from identity. By the bounded Lipschitz derivative of $H$ the change in $C_q$ has Frobenius norm $O_K(\sqrt n\|q-q'\|)$, which suffices for its clipped trace. The net costs only $\exp(O(n))$. The remaining superexponential failure bound on this operator event transfers to the planted sample since its likelihood ratio is bounded by $\exp(O(n))$. Choose $K$ large for the operator event to hold with probability tending to one.
\subsection{Volume near an approximate stationary point}\label{sec:local}

Use a small radius $r>0$, independent of dimension, and suppose $\|X\|_{\op}\le K\sqrt n$. Assume $\|g_q\|\le r^2$ and $\mathcal J_c(\lambda_q I-C_q)\le J+\epsilon$. A spherical set of directions $q'$ at distance $O_{K,c}(r)$ from $q$ satisfies
\begin{equation}\label{eq:grad}
        \|g_{q'}\|\le r+C_{K,c}r^2
\end{equation}
and has uniform sphere probability at least
\begin{equation}\label{eq:volume}
            \exp\{n[(d-1)\log(r)/n-J-\epsilon-o_n(1)]\}.
\end{equation}
In volume calculations a fixed factor such as $1/2$ contributes only to $o_n(1)$.

To see this work in the graph chart
\[
         q(w)=q\sqrt{1-\|w\|^2}+Qw .
\]
For the symmetric matrix $C_q-\lambda_q I$ replace the absolute values of its eigenvalues by their maxima with $c$, giving a positive definite matrix $D_q$. Take $w$ uniform on $D_q^{-1}$ times the ball of radius $r$ in $\R^{d-1}$. For $r<c/2$ this is within the chart. To first order the tangent gradient in the coordinates of $Q$ changes by $(C_q-\lambda_q I)w$, of norm at most $r$. For detail expand
\[
 \mathcal G(v)=(I-vv^\top)X^\top H(M^n,Xv)/n
\]
at $v=q$. The omitted normal component of the first derivative along $Qw$ has norm at most $\|g_q\|\|w\|$. The difference of $q(w)$ from $q+Qw$ costs $O_K(\|w\|^2)$ by boundedness of $H,H'$ and the operator bound. In the resulting expansion the only error requiring more than this bound comes from Taylor expanding $H$ entrywise. By boundedness of $H''$ it is at most
\[
                     C_K\left(n^{-1}\sum_i |(XQw)_i|^4\right)^{1/2}.
\]
The expectation of the average fourth power is $O_{K,c}(r^4)$ by the fourth moments of a uniform ball and the row norm bound $K\sqrt n$, since $d/n$ stays positive. Thus at least half the ellipsoid achieves~\eqref{eq:grad}. The chart area factor is at least one, and the ratio of the volume of the unit $(d-1)$-ball to the sphere area has log $O(\log d)$. The volume determinant gives~\eqref{eq:volume}.
\section{Proof of the replacement}\label{sec:transfer}

Give triples $(M^n,X,q)$ the distance
\[
       \min\left\{1,\ \|X-X'\|_F/\sqrt n+\|q-q'\|
                                 +\frac1n\sum_i\1_{\{M_i\ne M'_i\}}\right\}.
\]
By Kantorovich duality it suffices to show convergence of expectations under the two laws for any sequence of $1$-Lipschitz tests $\mathcal T_n$ with values in $[0,1]$. We can average the tests over simultaneous row permutations and right rotations since both laws are invariant. Thus take invariant tests. Write $b_n$ for the expectation on~\eqref{eq:surrogate} and fix $\alpha>0$.

\subsection{The smooth case with strict curvature}

Under the null hold a unit direction $q$ fixed and require
\[
   W_2(\mu_q,\nu)\le\delta,\qquad
   \|g_q\|\le r+C_{K,c}r^2,\qquad
   |\mathcal T_n(M^n,X,q)-b_n|>\alpha .
\]
First, the probability of the mark condition is at most $\exp[-n(I-\epsilon)]$ for small $\delta$ and large $n$, where
\begin{equation}\label{eq:cost}
 I=\KL(\nu\|\pi\otimes\gamma)
       =\Psi(p)+\beta\E[B F]+\tfrac12\beta^2a-\E\log(1+\beta f_b).
\end{equation}
Indeed the increasing change of variable $B\mapsto B+\beta f(M,B)$ given each mark has derivative $1+\beta f_b$. The input log density relative to standard normal is $\log h_{M,p}(B)$ and the change in half the second moment is $\beta\E[B F]+\beta^2 a/2$. The resulting log density ratio is continuous with at most linear growth, so on the mark event its empirical mean is at least $I-\epsilon$. Change of measure gives the bound.

Conditionally on the marked column, $g_q$ is centered Gaussian of covariance $\|H_q\|^2 I/n^2$. Bounding its density by the value at zero and using the Euclidean ball volume gives probability for the second test at most
\[
  \exp\left\{n\left[\frac{d-1}n\log r
                  +u^2\left(\frac12-\log(u\sqrt a)\right)+\epsilon\right]\right\}
\]
for small $\delta,r$ and large $n$, since $\|H_q\|^2/n$ is close to $a>0$.
Given both the marked column and the gradient, the remaining block off $q$ and $H_q$ is fresh standard Gaussian. The conditional matrix equals~\eqref{eq:surrogate} at those fixed inputs plus $n H_q g_q^\top Q^\top/\|H_q\|^2$. The extra term changes the test by at most $O(r)$. With it removed, the conditional mean differs from $b_n$ by at most $C\delta+o(1)$ uniformly on the mark event. Indeed take independent marked scalar rows of law $\nu$, optimally permute them to match the specified list in empirical quadratic transport, and rotate the right direction to $q$. These transformations preserve the mean by invariance. The root mean square mark discrepancy has mean at most $\delta+o(1)$ by iid convergence in quadratic transport and uniform integrability. The unit vectors along the transformed lists differ by at most a constant times the discrepancy since $H$ is bounded Lipschitz and the specified list has a lower norm bound after transformation. In case of a zero transformed vector use the same bound for the difference of the projections. The difference of the left projections has rank at most two, so coupling with a common residual Gaussian matrix gives the same bound on the expected normalized Frobenius change. Conditional Gaussian concentration now bounds the last test probability by $e^{-c_\alpha n}$ for sufficiently small $\delta,r$ and large $n$, with $c_\alpha>0$ independent of $\epsilon,\delta,r$.

\lead{Cancellation.}
Under the planted law the log likelihood divided by $n$ tends to $\mathcal I=\Psi(p)+u^2(p+\log(1-p))/2$ by Proposition~\ref{prop:entropy}. The costs computed above satisfy
\begin{equation}\label{eq:cancel}
            -I+u^2\left(\tfrac12-\log(u\sqrt a)\right)+J=-\mathcal I.
\end{equation}
Indeed $1-\beta T=(1+\beta f_b)^{-1}$, so the change of variables cancels the logarithm in the determinant. Use $\beta^2 a=u^2(1-p)$, $\beta a=u^2p$ and $\E f_b=\E[B F]-a$ for the remaining terms.

Consider observations with operator bound $K\sqrt n$ having some direction $q$ with mark error less than $\delta/2$, gradient norm at most $r^2$, determinant bound~\eqref{eq:uniform} and test deviation greater than $2\alpha$. For small fixed $r$ the directions of~\eqref{eq:volume} all pass the three tests just analyzed. Indeed choose $r$ small after $\delta$, using the operator bound to control the column change. Integrating the fixed-direction probability and dividing by the lower volume gives null probability at most
\[
             \exp\{n[-\mathcal I-c_\alpha+3\epsilon+o_n(1)]\}.
\]
Taking $\epsilon<c_\alpha/5$ first and restricting to log likelihood at most $n(\mathcal I+\epsilon)$ shows that the planted probability tends to zero. By Proposition~\ref{prop:rows},~\eqref{eq:tangent} and~\eqref{eq:uniform}, the actual fitted direction meets all the requirements except possibly the test deviation with high probability. Thus its test value differs from $b_n$ by at most $2\alpha$ with high probability. This proves the desired convergence for the smooth channel with strict curvature.

At $p=0$ even for finite entropy the normalized log likelihood tends to zero. For the matrix and marks alone, under the null each such test concentrates with exponential tails at scale one by Gaussian concentration conditional on the marks and bounded differences for the marks. The conclusion therefore transfers directly.
\subsection{Removing smoothness and strict curvature}\label{sec:nonsmooth}

Take $p>0$. In the approximations of Section~\ref{sec:common} we can arrange uniqueness and strict curvature at fixed $u$. Indeed further smooth a nonconstant regular channel by the Gaussian channel at a parameter $t$ arbitrarily close to one from below. Then $\Psi(q)$ for that channel becomes $\Psi(tq)$ by composition. With $x=tq$ the objective is
\[
            \Psi(x)+\frac{u^2}2\{x/t+\log(1-x/t)\},\qquad 0\le x<t .
\]
The derivative of the penalty in $t$ is $u^2x^2/(2t^2(t-x))$, strictly increasing in $x$. Hence distinct maximizing intervals for different $t$ have disjoint interiors by increasing differences. Only countably many $t$ allow multiple maximizers. The derivative of the objective in $x$ at a positive stationary point has strictly positive partial derivative in $t$. By the implicit function theorem the stationary locus is locally the graph of $t$ as a smooth function of $x$. Zero curvature can occur only at critical values of these functions, a null set by the one-dimensional Sard theorem and a countable cover. All the approximating maximizers approach $p>0$. These choices preserve the convergence requirements of Section~\ref{sec:common}.

Use the joint sample with flags of Section~\ref{sec:common}. Write $X'$ for the smooth observations and $X$ for the original, $I$ for the set of disagreements, and $D$ for the diagonal projector onto $I$. Use the fitted directions coupled as in~\eqref{eq:axischange}. Draw a surrogate $(M^{0},e_0,z,f,W)$ for the smooth experiment by its conditional law in the smooth coupling given that experiment and its fitted axis. This extra draw need not use the truth or the differing rows of $X$. For the symmetric sign convention one may first couple the smooth axis to its surrogate and use its random sign to orient the original estimated line. The signs are fair given the data, with exceptional eigenspace ties handled separately on events of vanishing probability.

All errors below are in probability as $n,d$ grow and then $k$ increases. Couple the disagreement rows of $X$ to corresponding rows of a fresh iid Gaussian matrix $N$ by retaining their off-truth Gaussian parts and giving them independent Gaussian coordinates along the truth. Complete $N$ independently on unused rows. Conditional on the generative direction before any sign choice for evaluation, marks, flags, smooth data, smooth axis and surrogate, $N$ is standard Gaussian with a conditional law independent of all these variables. The replacement costs $o_p(\sqrt n)$ in Frobenius norm. In fact $\E\|D(X-N)\|_F^2/n$ is bounded by twice $\delta_*$ plus twice the second moment of the original scalar on disagreement, which vanishes by integrability. Consequently
\begin{equation}\label{eq:patch}
       X=(I_n-D)(z e_0^\top+P_f^\perp W P_{e_0}^\perp)+DN+o_p(\sqrt n)
\end{equation}
in Frobenius norm. The marks and direction already have the desired small errors.
Put $W_D=(I_n-D)W+DN$. In~\eqref{eq:patch} we can use
\[
                        z e_0^\top+P_f^\perp W_D P_{e_0}^\perp
\]
at the same error. Indeed $\|Dz\|+\|Df\|=o_p(\sqrt n)$ even for the selected set, by the small fraction of disagreements and uniform integrability of the scalar squares. Also $\|f\|/\sqrt n$ is bounded below with high probability. The correction from moving the left projection through the mask has Frobenius norm bounded by a constant times
\[
        \frac{\|Df\|}{\|f\|}\big(\|W\|_{\op}+\|N\|_{\op}\big),
\]
by expanding the rank-one projection. The extra right column of $DN$ costs $\|DNe_0\|=o_p(\sqrt n)$ by independence.

The mask can depend on $W$. For every \emph{fixed} mask, condition on $(M^0,z,f,e_0)$ in the surrogate, leaving $W,N$ independent standard Gaussian. The test on the last display has the same conditional mean for every fixed mask and deviations of size $\alpha$ have probability at most $2\exp(-n\alpha^2/2)$. The number of masks on at most $\eta n$ rows is at most $\exp(nH_2(\eta))$ for $0<\eta<1/2$. Choose $\eta$ small for the desired $\alpha$, then $k$ large. Thus even for the selected mask the test has expectation within $\alpha+o(1)$ of the smooth surrogate expectation.

Finally the latter experiment approaches the desired surrogate directly. Couple the scalar lists row by row in quadratic transport by Section~\ref{sec:common}, with common $e_0,W$. The change of the rank-one projection is small as before by the positive limiting norm of $f$ after normalization. This proves convergence of the test expectations for arbitrary sequences of tests. By duality we have~\eqref{eq:replacement}, completing the proof of Theorem~\ref{th:replace}.\fin
\section{Proof scope and reproducibility}\label{sec:checks}

The results are analytical. The programs for Section~\ref{sec:numeric} evaluate examples and do not supply hypotheses for the theorems. The code companion \href{https://github.com/joshnunley/prescribed-training-margin/tree/v1.0.0}{\texttt{prescribed-training-margin}} includes separate implementations of the fixed-height projections and the product algorithm, the paired data, and instructions for regenerating the figure, table and stopping diagnostics.

The Lean files check selected arguments in these proofs. They include the countable exceptional set, predictive entropy tail bounds, the passage from posterior moment estimates to prediction, the cost cancellation in~\eqref{eq:cancel}, the scalar variational calculation given a root, and the projection and stability inequalities. Further checks cover the square-root coefficient from the Taylor remainder, the scalar iteration under its analytic hypotheses, the fit and validation bounds, the correction steps under dual slack and the direct stopping test in Section~\ref{sec:diagnostic}. The guide gives the precise input assumptions for each calculation. The interpolation, concentration and cavity limits, the spectral and volume arguments, the Gaussian comparisons, state evolution and the remaining analytical estimates are written proofs. In particular, the full probabilistic theorems have no end-to-end Lean certification.

\lead{Authorship and AI use.}
Joshua Nunley directed this research. OpenAI Codex (GPT-6) was used extensively in developing the mathematics, writing and revising proofs, preparing the manuscript and software, constructing the Lean proofs and running checks. Separate model assessments informed the exposition and comparisons to previous work. Model assessments are distinct from human checking.
\begingroup\small\raggedright

\endgroup

\begin{thebibliography}{27}
\providecommand{\natexlab}[1]{#1}
\providecommand{\url}[1]{\texttt{#1}}
\expandafter\ifx\csname urlstyle\endcsname\relax
  \providecommand{\doi}[1]{doi: #1}\else
  \providecommand{\doi}{doi: \begingroup \urlstyle{rm}\Url}\fi

\bibitem[Asgari et~al.(2025)Asgari, Montanari, and Saeed]{asgari}
Kiana Asgari, Andrea Montanari, and Basil Saeed.
\newblock {Local minima of the empirical risk in high dimension: General theorems and convex examples}.
\newblock \href{https://arxiv.org/abs/2502.01953}{arXiv:2502.01953}, 2025.

\bibitem[Aubin et~al.(2020)Aubin, Krzakala, Lu, and Zdeborov\'a]{aubin}
Benjamin Aubin, Florent Krzakala, Yue~M. Lu, and Lenka Zdeborov\'a.
\newblock {Generalization error in high-dimensional perceptrons: Approaching Bayes error with convex optimization}.
\newblock \href{https://arxiv.org/abs/2006.06560}{arXiv:2006.06560}, 2020.

\bibitem[Barbier and Macris(2017)]{bayadaptive}
Jean Barbier and Nicolas Macris.
\newblock The adaptive interpolation method: A simple scheme to prove replica formulas in {Bayesian} inference.
\newblock \href{https://arxiv.org/abs/1705.02780}{arXiv:1705.02780}, 2017.

\bibitem[Barbier et~al.(2017{\natexlab{a}})Barbier, Krzakala, Macris, Miolane, and Zdeborov\'a]{glm}
Jean Barbier, Florent Krzakala, Nicolas Macris, L\'eo Miolane, and Lenka Zdeborov\'a.
\newblock {Optimal Errors and Phase Transitions in High-Dimensional Generalized Linear Models}.
\newblock \href{https://arxiv.org/abs/1708.03395}{arXiv:1708.03395}, 2017{\natexlab{a}}.

\bibitem[Barbier et~al.(2017{\natexlab{b}})Barbier, Macris, and Miolane]{layered}
Jean Barbier, Nicolas Macris, and L\'eo Miolane.
\newblock The layered structure of tensor estimation and its mutual information.
\newblock \href{https://arxiv.org/abs/1709.10368}{arXiv:1709.10368}, 2017{\natexlab{b}}.

\bibitem[Bayati and Montanari(2010)]{bayatimp}
Mohsen Bayati and Andrea Montanari.
\newblock The dynamics of message passing on dense graphs, with applications to compressed sensing.
\newblock \href{https://arxiv.org/abs/1001.3448}{arXiv:1001.3448}, 2010.

\bibitem[Buhot and Gordon(1997)]{buhot}
Arnaud Buhot and Mirta~B. Gordon.
\newblock {Phase transitions in optimal unsupervised learning}.
\newblock \href{https://arxiv.org/abs/cond-mat/9709274}{arXiv:cond-mat/9709274}, 1997.

\bibitem[Cand{\`e}s and Sur(2018)]{candessur}
Emmanuel~J. Cand{\`e}s and Pragya Sur.
\newblock {The phase transition for the existence of the maximum likelihood estimate in high-dimensional logistic regression}.
\newblock \href{https://arxiv.org/abs/1804.09753}{arXiv:1804.09753}, 2018.

\bibitem[Celentano(2022)]{celentano}
Michael Celentano.
\newblock {Sudakov-Fernique post-AMP, and a new proof of the local convexity of the TAP free energy}.
\newblock \href{https://arxiv.org/abs/2208.09550}{arXiv:2208.09550}, 2022.

\bibitem[Chen and {El Alaoui}(2026)]{chen}
August~Y. Chen and Ahmed {El Alaoui}.
\newblock {How abundant are good interpolators?}
\newblock \href{https://arxiv.org/abs/2606.06469v2}{arXiv:2606.06469v2}, 2026.

\bibitem[{Conde Mendes} et~al.(2026){Conde Mendes}, Bardone, Koller, {Medina Moreira}, Erba, Troiani, and Zdeborov\'a]{conde}
Vicente {Conde Mendes}, Lorenzo Bardone, C\'edric Koller, Jorge {Medina Moreira}, Vittorio Erba, Emanuele Troiani, and Lenka Zdeborov\'a.
\newblock {A solvable high-dimensional model where nonlinear autoencoders learn structure invisible to PCA while test loss misaligns with generalization}.
\newblock \href{https://arxiv.org/abs/2602.10680}{arXiv:2602.10680}, 2026.

\bibitem[Furudoi et~al.(2026)Furudoi, Takahashi, and Ochiai]{score}
Tomoharu Furudoi, Takumi Takahashi, and Hideki Ochiai.
\newblock {State-Evolution-based Score Matching for Generalized Approximate Message Passing}.
\newblock \href{https://arxiv.org/abs/2606.29224}{arXiv:2606.29224}, 2026.

\bibitem[Gordon(1985)]{gordon}
Yehoram Gordon.
\newblock Some inequalities for {Gaussian} processes and applications.
\newblock \emph{Israel Journal of Mathematics}, 50\penalty0 (4):\penalty0 265--289, 1985.
\newblock \href{https://doi.org/10.1007/BF02759761}{doi:10.1007/BF02759761}.

\bibitem[Herbrich et~al.(2001)Herbrich, Graepel, and Campbell]{bpm}
Ralf Herbrich, Thore Graepel, and Colin Campbell.
\newblock Bayes point machines.
\newblock \emph{Journal of Machine Learning Research}, 1:\penalty0 245--279, 2001.
\newblock \href{https://www.jmlr.org/papers/v1/herbrich01a.html}{JMLR}.

\bibitem[Huang(2024)]{huang}
Brice Huang.
\newblock {Capacity Threshold for the Ising Perceptron}.
\newblock \href{https://arxiv.org/abs/2404.18902}{arXiv:2404.18902}, 2024.

\bibitem[Huang et~al.(2024)Huang, Montanari, and Pham]{hmp}
Brice Huang, Andrea Montanari, and Huy~Tuan Pham.
\newblock {Sampling from Spherical Spin Glasses in Total Variation via Algorithmic Stochastic Localization}.
\newblock \href{https://arxiv.org/abs/2404.15651}{arXiv:2404.15651}, 2024.

\bibitem[Kamilov et~al.(2012)Kamilov, Rangan, Fletcher, and Unser]{kamilov}
Ulugbek~S. Kamilov, Sundeep Rangan, Alyson~K. Fletcher, and Michael Unser.
\newblock {Approximate Message Passing with Consistent Parameter Estimation and Applications to Sparse Learning}.
\newblock \href{https://arxiv.org/abs/1207.3859}{arXiv:1207.3859}, 2012.

\bibitem[Lelarge and Miolane(2019)]{lelmix}
Marc Lelarge and L\'eo Miolane.
\newblock Asymptotic {Bayes} risk for {Gaussian} mixture in a semi-supervised setting.
\newblock \href{https://arxiv.org/abs/1907.03792}{arXiv:1907.03792}, 2019.

\bibitem[Lesieur et~al.(2016)Lesieur, {De Bacco}, Banks, Krzakala, Moore, and Zdeborov\'a]{lesieurcluster}
Thibault Lesieur, Caterina {De Bacco}, Jess Banks, Florent Krzakala, Cris Moore, and Lenka Zdeborov\'a.
\newblock Phase transitions and optimal algorithms in high-dimensional {Gaussian} mixture clustering.
\newblock \href{https://arxiv.org/abs/1610.02918}{arXiv:1610.02918}, 2016.

\bibitem[Maillard et~al.(2019)Maillard, {Ben Arous}, and Biroli]{maillard}
Antoine Maillard, G\'erard {Ben Arous}, and Giulio Biroli.
\newblock {Landscape Complexity for the Empirical Risk of Generalized Linear Models}.
\newblock \href{https://arxiv.org/abs/1912.02143}{arXiv:1912.02143}, 2019.

\bibitem[Montanari and Zhou(2026)]{mze}
Andrea Montanari and Kangjie Zhou.
\newblock Replica symmetry breaking and algorithmic thresholds in empirical risk minimization under multi-index model.
\newblock \href{https://arxiv.org/abs/2606.28573v2}{arXiv:2606.28573v2}, 2026.

\bibitem[Montanari et~al.(2019)Montanari, Ruan, Sohn, and Yan]{montmargin}
Andrea Montanari, Feng Ruan, Youngtak Sohn, and Jun Yan.
\newblock {The generalization error of max-margin linear classifiers: Benign overfitting and high dimensional asymptotics in the overparametrized regime}.
\newblock \href{https://arxiv.org/abs/1911.01544}{arXiv:1911.01544}, 2019.

\bibitem[Montanari et~al.(2021)Montanari, Zhong, and Zhou]{mzz}
Andrea Montanari, Yiqiao Zhong, and Kangjie Zhou.
\newblock {Tractability from overparametrization: The example of the negative perceptron}.
\newblock \href{https://arxiv.org/abs/2110.15824}{arXiv:2110.15824}, 2021.

\bibitem[Reimann and {Van den Broeck}(1996)]{reimann}
Peter Reimann and Christian {Van den Broeck}.
\newblock Learning by examples from a nonuniform distribution.
\newblock \emph{Physical Review E}, 53:\penalty0 3989--3998, 1996.
\newblock \href{https://doi.org/10.1103/PhysRevE.53.3989}{doi:10.1103/PhysRevE.53.3989}.

\bibitem[S\'aenz and Sur(2026)]{saenz}
Manuel S\'aenz and Pragya Sur.
\newblock {Characterizing Finite-Dimensional Posterior Marginals in High-Dimensional GLMs via Leave-One-Out}.
\newblock \href{https://arxiv.org/abs/2601.00091}{arXiv:2601.00091}, 2026.

\bibitem[Taheri et~al.(2020)Taheri, Pedarsani, and Thrampoulidis]{taheri}
Hossein Taheri, Ramtin Pedarsani, and Christos Thrampoulidis.
\newblock {Sharp Asymptotics and Optimal Performance for Inference in Binary Models}.
\newblock \href{https://arxiv.org/abs/2002.07284}{arXiv:2002.07284}, 2020.

\bibitem[Zhong et~al.(2020)Zhong, Su, and Fan]{pca}
Xinyi Zhong, Chang Su, and Zhou Fan.
\newblock {Empirical Bayes PCA in high dimensions}.
\newblock \href{https://arxiv.org/abs/2012.11676}{arXiv:2012.11676}, 2020.

\end{thebibliography}
\end{document}